\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage[affil-it]{authblk}
\usepackage{microtype,enumitem,needspace,etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{0.42em}{}{}
\patchcmd{\l@part}{2.25em}{1.1em}{}{}
\makeatother
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,topsep=4pt,itemsep=3pt}
\usepackage[bottom]{footmisc}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\hypersetup{
  pdftitle={Banach Duality without the Power Set Axiom: Iteration and Countable Powers},
  pdfauthor={Yangfan Sun, Zhenyu Sun, Chengxuan Zhang},
  pdfsubject={Iterated continuous duals and countable exponentiation for Banach spaces},
  pdfkeywords={continuous dual, countable power, Banach limit, symmetric extension, orthogonal group}
}

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\B}{\mathsf{B}}
\newcommand{\BL}{\mathsf{BL}}
\newcommand{\CE}{\mathsf{CE}_{\omega}}
\newcommand{\BD}{\mathsf{BD}}
\newcommand{\BCE}{\mathsf{BCE}}
\newcommand{\Pow}{\operatorname{Pow}}
\newcommand{\Dual}{\operatorname{Dual}}
\newcommand{\Iter}{\operatorname{Iter}}
\newcommand{\HOD}{\operatorname{HOD}}
\newcommand{\OD}{\operatorname{OD}}
\newcommand{\Ord}{\operatorname{Ord}}
\newcommand{\tc}{\operatorname{tc}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\BO}{\mathsf{BO}}
\newcommand{\BK}{\mathsf{BK}}
\newcommand{\BN}{\mathsf{BN}}
\newcommand{\BPow}{\mathsf{BPow}}
\newcommand{\SC}{\mathsf{SC}}
\newcommand{\Names}{\mathcal{N}}
\newcommand{\ldb}{\mathopen{[\![}}
\newcommand{\rdb}{\mathclose{]\!]}}

\DeclareMathOperator{\Con}{Con}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\Add}{Add}
\DeclareMathOperator{\cf}{cf}
\DeclareMathOperator{\dens}{dens}
\DeclareMathOperator{\sgn}{sgn}

\numberwithin{equation}{section}

\title{Banach Duality without the Power Set Axiom:\\Iteration and Countable Powers}
\author{Yangfan Sun, Zhenyu Sun, and Chengxuan Zhang\thanks{Chengxuan Zhang, ORCID \href{https://orcid.org/0009-0000-6562-8024}{0009-0000-6562-8024}.}}
\date{December 10, 2026}

\begin{document}
\maketitle

\begin{abstract}
We answer Questions 14.9 and 11.14 posed in \emph{Functional Analysis without the Power Set Axiom: Set Existence, Duality, and Model Separation}. Our base theory omits Power Set and retains full Separation and Collection, Dependent Choice, and the power set of $\omega$.

Relative to the consistency of ZFC, we construct two models in which $c_0(\mathbb{N})$ has a third full continuous dual but no fourth. Both models admit a Banach limit, satisfy Freiling's countable null-section principle, and contain the countable power of every set. In each construction, a relative spectral gap for the free group $F_2$ bounds the size of the dual of $\ell^\infty(\mathbb{N})$ in an inner model. The dual has outer cardinality equal to the continuum $\chi$, while the inner model's power set of the reals has outer cardinality $\chi^+$.

Relative to the consistency of ZFC with a supercompact cardinal, we construct a model in which every real Banach space has its full continuous dual, yet a nonseparable real Hilbert space has no set of all its countable sequences. The model contains each external sequence in this Hilbert space individually and the entire external dual of every internal Banach space. For an infinite-dimensional real Hilbert space $U$, we classify representations of $O(U)$ by surjective linear isometries on real Banach spaces under the hypothesis that each vector has finite-dimensional support. Without assuming continuity of the action, we show that each such Banach space is equivariantly isomorphic to $Z\oplus U^d$, where $Z$ is fixed pointwise and $d$ is finite.
\end{abstract}

{\small\noindent\textit{MSC 2020.}
Primary 03E35, 46B10. Secondary 03E25, 03E30, 46B26, 46L55.

\par}

\clearpage
\setcounter{tocdepth}{1}
{\small\tableofcontents}
\clearpage

\section{Introduction}
\label{intro:section}

A bounded linear functional on a real Banach space $E$ is a graph in
$E\times\R$. A sequence in $E$ is a graph in $\omega\times E$.
In $\mathsf{ZF}$, Power Set and Separation collect the graphs of each kind
into a set, giving the continuous dual $E^*$ and the countable power
$E^\omega$. Without Power Set, a model may contain every individual
graph of one kind and still lack the set of all such graphs.
We study how these two collection problems interact, first for the
successive duals of $c_0(\N)$ and then for arbitrary real Banach spaces.

The first two duals of $c_0(\N)$ can be constructed from the power set
of $\omega$. Coordinate evaluations identify them with
$\ell^1(\N)$ and $\ell^\infty(\N)$, whose elements are real sequences.
Write $X=\ell^\infty(\N)$. Each bounded linear functional on $X$ can be
coded by a subset of $\R$. The preceding paper
\cite[Theorem~6.12]{Sun} shows that, in the absence of the power set of
$\R$, the fourth dual of $c_0(\N)$ exists exactly when there is no
Banach limit. Question~14.9 of \cite{Sun} asks whether a Banach limit
and the existence of the \emph{third} dual $X^*$ already imply the
existence of the power set of $\R$, either alone or with Freiling's
countable null-section principle $\mathsf{F}$.

In the random models of \cite[Theorem~13.13 and Corollary~13.14]{Sun},
the inner model is defined using a ground-model parameter. Its dual
of $X$ and its power set of $\R$ have the same external cardinality,
so hereditary-size cuts retain or discard the two sets together.
We construct two inner models in which these cardinalities differ.
The resulting cuts retain $X^*$ and a Banach limit, satisfy $\mathsf{F}$,
and have countable powers for all sets. The dual tower of $c_0(\N)$
ends at its third dual in each cut.

The global question goes in the other direction. If every real Banach
space has a full dual, then dual formation can be iterated any finite
number of times. Does this imply that every Banach space has a countable
power \cite[Question~11.14]{Sun}? The model with universal duals in
\cite[Theorem~13.17]{Sun} also has countable powers for all Banach spaces.
Our counterexample separates the two operations even on a Hilbert space
whose dual and countable power have the same external cardinality.
The distinction comes from the symmetries of the names for their elements.

\subsection*{The base theory and the two separations}

We use the base theory of \cite{Sun}, in the setting of the foundational
proposal of Mumford and Friedman \cite{MF}. In classical first-order logic,
let
\begin{equation}\label{intro:base}
 \B = \mathsf{ZF}^{-\mathcal{P}}_{\mathrm{Coll}} + \mathsf{DC} + \Pow(\omega).
\end{equation}
Here $\mathsf{ZF}^{-\mathcal{P}}_{\mathrm{Coll}}$ consists of Extensionality,
Foundation, Pairing, Union, Empty Set, Infinity, and the full Separation
and Collection schemes. Collection and Separation imply Replacement.
In the absence of Power Set, Replacement alone does not imply
Collection \cite{GHJ}. Dependent Choice ($\mathsf{DC}$) asserts that
every serial relation on a nonempty set admits an infinite chain.
We use $\N=\omega=\{0,1,\ldots\}$, and all vector spaces are real.

For any set $A$, write
\[
 \Pow(A) \;\equiv\; \exists P\,\forall z\,(z \in P \longleftrightarrow z \subseteq A).
\]
A Banach space consists of a carrier and the graphs of addition, scalar
multiplication, and the norm. Completeness quantifies over individual
Cauchy sequences. We use the same letter for a space and its carrier
when the structure is clear. For a normed space $E$, $\Dual(E)$ asserts
that the graphs of all bounded linear functionals $E\to\R$ form a set
$E^*$. Replacement then gives the operator norm on $E^*$.
Write $\Iter_n(E)$ for the existence of the first $n$ successive full
continuous duals of $E$.

\begin{definition}\label{def:principles}
Universal Banach duality $(\BD)$ asserts $\Dual(E)$ for every Banach
space $E$. Banach countable exponentiation $(\BCE)$ asserts that all
functions $\omega\to E$ form a set for every Banach space $E$.
We write $\CE$ for the analogous assertion for every set.
\end{definition}

\begin{definition}\label{intro:BL}
Let $\sigma$ be the left shift on $X=\ell^\infty(\N)$, so that
$(\sigma x)_n=x_{n+1}$. A \emph{Banach limit} is a positive linear
functional $L_0:X\to\R$ such that $L_0(\ind)=1$,
$L_0(\sigma x)=L_0(x)$ for all $x\in X$, and
$L_0(x)=\lim_n x_n$ for every convergent sequence $x$.
We write $\BL$ for the existence of a Banach limit.
\end{definition}

Positivity and normalization give $\|L_0\|=1$. Shift invariance forces
$L_0$ to vanish on finitely supported sequences, hence on $c_0(\N)$
by continuity. Agreement with ordinary limits follows.

\begin{definition}\label{intro:F}
For $s\in[0,1]^\N$, let $d_n(s)$ be the sequence obtained by deleting
$s_n$ and reindexing the remaining terms in order. Freiling's
\emph{countable null-section principle} $\mathsf{F}$
\cite[Definition~13.7]{Sun} asserts the following. Let $f$ be a set
function with domain $[0,1]^\N$ such that each $f(t)\subseteq[0,1]$
is contained in a Borel null set given by a real code. Then some
$s\in[0,1]^\N$ satisfies
\[
 s_n\notin f(d_n(s)) \qquad(n\in\N).
\]
\end{definition}

One may equivalently use coded null $G_\delta$ covers. The statement
quantifies over individual functions and codes, so it makes sense in
$\B$ even when the power set of $[0,1]$ fails to exist.

\begin{theorem}[Third-dual separation]\label{intro:main}
If $\mathsf{ZFC}$ is consistent, then so is
\[
 \B + \mathsf{F} + \BL + \CE + \Dual(\ell^\infty(\N)) + \neg\Pow(\R).
\]
In every model of this theory, the first three full continuous duals of
$c_0(\N)$ exist as Banach spaces and the fourth does not.
\end{theorem}

\begin{theorem}[Universal duals without countable powers]\label{main:separation}
Let $\SC$ assert the existence of a supercompact cardinal. Then
\begin{equation}\label{eq:main-consistency}
 \Con(\mathsf{ZFC} + \SC) \;\Longrightarrow\; \Con(\B + \BD + \neg\BCE).
\end{equation}
More precisely, the forcing construction over a ground universe
satisfying $\mathsf{ZFC}+\SC$ gives an extension $W$ with a transitive
set $M$ of pure sets satisfying the following conditions.
\begin{enumerate}
 \item $M \models \B$, $\R^M = \R^W$, and $({}^\omega M)^W \subseteq M$.
 \item For every Banach space $X$ in $M$, the full external dual
       $(X^*)^W$ belongs to $M$.
 \item For some nonseparable Hilbert space $E$ in $M$, the set
       $(E^\omega)^W$ does not belong to $M$.
\end{enumerate}
\end{theorem}

Under the respective consistency hypotheses, neither $\BD$ nor $\BCE$
implies the other over $\B$. In Theorem~\ref{intro:main}, the Banach
space $D=X^*$ witnesses the failure of $\BD$ because $D^*$ would be the
fourth dual of $c_0(\N)$. In Theorem~\ref{main:separation}, the witness
to the failure of $\BCE$ is $E$. The latter model contains a well-ordering
of $\R$ and every finite iterated power set of $\R$, so it refutes
$\mathsf{F}$ (Proposition~\ref{scope:ground-core}). Whether the second
construction's large-cardinal hypothesis can be removed remains open.

\subsection{Separating the third dual from the real power set}

For Theorem~\ref{intro:main}, let $W$ be a random extension of $L$ with
$\chi=\mathfrak{c}^W=\aleph_2^L$. We construct an inner model
$N\models\mathsf{ZF}+\mathsf{DC}$ with the same reals as $W$ and prove
\begin{equation}\label{intro:cardinal-separation}
 |(X^*)^N|^W = \chi, \qquad |\mathcal{P}^N(\R)|^W = \chi^+.
\end{equation}
Each functional graph and each subset of $\R$ in $N$ has hereditary
size at most $\chi$ in $W$. Thus $M=N\cap H_{\chi^+}^W$ contains the
entire dual $(X^*)^N$ and every individual subset of $\R$ in $N$.
The collection $\mathcal{P}^N(\R)$ is too large to belong to $M$.
The verification of Collection in $M$ depends on how $N$ is formed.

In Part~\ref{part:hod}, each random block is indexed by the free group
$\Gamma=F_2$. The principal blocks determine the parameter
\[
 \mathcal C=\langle\R^W\cap L[r_\alpha]:\alpha<\chi\rangle,
 \qquad N=\HOD_{\R,\mathcal C}^W.
\]
Unions of these fields over ground-model subsets of $\chi$ yield
$\chi^+$ distinct sets of reals. Translations within a block preserve
$L[r_\alpha]$, so the induced automorphisms fix the name for $\mathcal C$
with Boolean value one. We reserve $\omega_1^L$ auxiliary blocks for
the transpositions used to prove $\mathsf{F}$.

In Part~\ref{part:symmetric}, we partition the coordinates into $\chi$
colors of size $\omega_1^L$ and use color-preserving permutations moving
only countably many coordinates in $L$. The symmetric model contains
the sets of random reals of each color. Unions over ground-model sets
of colors again give $\chi^+$ distinct sets. Within each relevant color
we can enlarge any countable set of coordinates outside a prescribed
countable support to a union of free $F_2$-orbits disjoint from that support.

In both constructions we bound the number of functionals by averaging
the random output of a positive functional. The resulting functional
on a ground-model $L^\infty$-space is invariant under shifts outside a
countable support $S$. The adjacency bound $2\sqrt3$ for the
$4$-regular tree gives a spectral gap on the orthogonal complement of
the fixed factor. Adapting the argument of Li and Ng
\cite[Theorem~2.2]{LiNg}, we obtain factorization through conditional
expectation onto that factor. The fixed variables include the sequence
index $n$ as well as the random coordinates in $S$, so finite additivity
along $\N$ is compatible with the factorization.

Multiplying an input by event indicators recovers all local integrals
of the output. These determine its value modulo null sets. In the first
construction we recover the functional up to forced equality, and in
the second we recover its evaluation operators on larger supports.
For each $S$ the relevant ground-model algebra has size at most
$\mathfrak c^L$. There are at most $2^{\mathfrak c^L}=\chi$ possible
restrictions and at most $\chi$ supports. Jordan decomposition gives
the same upper bound for the full dual. Scalar multiples of a coordinate
evaluation give the matching lower bound.

To obtain a Banach limit in $N$, we lift a ground-model Banach limit
using Radon--Nikodym densities in Part~\ref{part:hod} and equivariant
evaluation operators in Part~\ref{part:symmetric}. Finally,
Part~\ref{part:duality} proves in $\B$ that a Banach limit together
with $\Dual(X)$ and $\Dual(X^*)$ implies $\Pow(\R)$. The proof uses
a complemented copy of $\ell^1(2^\N)$ in $X^*$.

\subsection{Separating universal duals from countable powers}

The Hilbert space in Theorem~\ref{main:separation} satisfies
\[
 |(E^*)^W|^W=|E|^W=|(E^\omega)^W|^W<\delta
\]
by the Riesz representation theorem and Lemma~\ref{dual:smallness}.
The two collections also have the same hereditary size, since the
transitive closure of each contains every element of $E$ and the
graphs add at most $|E|^W$ further objects. We distinguish them by
how their members transform under permutations of the forcing coordinates.

In Part~\ref{part:hilbert}, let $V$ be a Laver-prepared ground model
with a supercompact cardinal $\delta$, and put
$\mu=(\delta^+)^V$ and $\nu=((2^\delta)^+)^V$.
Cohen forcing $\Add(\delta,\nu)$ followed by Prikry forcing gives
$V'$ in which $\delta$ is a singular strong limit of cofinality
$\omega$ and $2^\delta\ge\nu$. A partial order $\mathbb P$ from $V$
remains $<\mu$-distributive over $V'$. In $W=V'[G]$, its generic
labels replace each $h\in H=\ell^2(\omega_1;\R)$ by a set $A_h$
of $\mu$ labels. Transporting the Hilbert space structure along
$h\mapsto A_h$ gives $E$.

Each admissible name has a single closed separable subspace $B\subseteq H$
such that every hereditary subname $\rho$ has a support of the form
$(B+F_\rho,\xi_\rho)$, where $\dim F_\rho<\infty$ and $\xi_\rho<\mu$
bounds the label indices to be fixed. The subspace $B$ is common to the
whole name. Given a countable sequence of elements of $M$, choose
admissible names for them in $W$. Distributivity places the sequence of
names in $V'$. The closed span of their common subspaces and the extra
directions at each root is separable, so it serves as a common subspace
for a name of the sequence. This proves $({}^\omega M)^W\subseteq M$.
For any proposed common subspace $B$ for a name of $E^\omega$, however,
an orthonormal sequence in $B^\perp$ gives an element that cannot be
supported over $B$ by finitely many extra directions.

Part~\ref{part:duals} explains why a single common subspace suffices
for the dual of any Banach space $X$ in $M$. Completeness, applied to
a convergent series of translates, gives vector representatives invariant
under all permutations of label copies outside $B$. The orthogonal
group $O(U)$ of $U=B^\perp$ then acts on $X$ by surjective linear
isometries, and each vector is fixed by the pointwise stabilizer of
some finite-dimensional subspace of $U$.

Theorem~\ref{main:representation} identifies $X$ equivariantly with
$Z\oplus U^d$ for a finite $d$, where $Z=X^{O(U)}$. The argument
requires no continuity of the group homomorphism. Riesz representation
on each copy of $U$ gives every $\phi\in(X^*)^W$ a support $F_\phi$
of dimension at most $d$. The bound is uniform, while the subspace
may depend on $\phi$.

Finally, the cardinal arithmetic in $W$ bounds both $|X|^W$ and
$|(X^*)^W|^W$ strictly below $\delta$. We choose fewer than $\delta$
representatives covering $X$ and closed under $O(U)$. Distributivity
places this family in $V'$, then each functional's table of values
on the family, and finally the set of all these tables. Their graph
names together form an admissible name for $(X^*)^W$.

\subsection{Real coding and elementary set existence}
\label{intro:coding}

Coding Dedekind cuts in $\Q$ by subsets of $\omega$ and fixing a bijection
$\omega\times\omega\to\omega$ gives codes for real sequences in
$\mathcal P(\omega)$. Separation and Replacement therefore yield $\R$
and $\R^\omega$ in $\B$. Finite products, finite words, and images
under definable functions are sets by Replacement and Union. Separating
the bounded, absolutely summable, and null sequences from $\R^\omega$
gives $\ell^\infty(\N)$, $\ell^1(\N)$, and $c_0(\N)$, respectively.
Their completeness proofs use coordinatewise limits of individual
Cauchy sequences.

A fixed coding of pairs of a real sequence and a real by a single real
identifies any individual functional graph on $\ell^\infty(\N)$ with
a subset of $\R$. This bounds its external hereditary size by
$\mathfrak c^W$ in our random extensions.

For a cardinal $\lambda$ in an outer $\mathsf{ZFC}$ universe $W$, put
\[
 H_\lambda^W = \{x\in W:|\tc(\{x\})|^W<\lambda\},
\]
where $\tc$ denotes transitive closure. Superscripts on cardinalities
specify the universe in which they are computed. In particular, the
sizes in \eqref{intro:cardinal-separation} are computed in $W$.
The arguments using full Choice in the model constructions take place
in the indicated $\mathsf{ZFC}$ universes.

\Needspace{13\baselineskip}
\part{A Model from Intermediate Real Fields}
\label{part:hod}

We construct the first model for Theorem~\ref{intro:main} in a random extension $W$ of $L$. Its central parameter is the sequence $\mathcal C$ of real fields of the intermediate extensions generated by the first $\aleph_2^L$ random blocks. This sequence distinguishes many subsets of $\R$. Shifting the bits within each block preserves every field in the sequence. We use these shifts to bound the number of functionals in $N=\HOD_{\R,\mathcal C}^W$.

\section{The random extension and its inner model}
\label{md:setup}

Work over $V=L\models\mathsf{ZFC}+\mathsf{GCH}$. Let $J$ be a disjoint copy of $\omega_1^L$ and let $\Gamma$ be the free group on two generators. Write
\[
 \kappa=\aleph_2^L,\qquad I=\kappa\sqcup J,\qquad \Gamma=F_2=\langle a,b\rangle.
\]
Equip the compact product space
\[
 Z = 2^{I \times \Gamma}
\]
with the fair product measure $\mu$. In $L$, let $\mathbb B$ be the complete measure algebra of the product $\sigma$-algebra modulo null sets. Let $G\subseteq\mathbb B$ be an $L$-generic ultrafilter and set
\[
 W = L[G].
\]
Write $r_i\in 2^\Gamma$ for the generic configuration at block $i\in I$. We use the same notation for the coordinate maps on $Z$. A constructible enumeration of $\Gamma$ and ternary expansions with digits $0,2$ give a Borel injection $\iota:2^\Gamma\to\R$ with a Borel inverse on its range. Both maps have codes in $L$, so $L[\iota(r_i)]=L[r_i]$.

\begin{lemma}\label{md:random-supports}
The algebra $\mathbb B$ satisfies the countable chain condition \textup{(ccc)}. Each name forced to be a real is equivalent to a Borel function of the generic blocks in some countable $S\subseteq I$, with both the code and $S$ in $L$. Moreover,
\[
 |\mathbb{B}|^L = \kappa, \qquad \mathfrak{c}^W = \kappa, \qquad (\kappa^+)^W = (\kappa^+)^L.
\]
\end{lemma}

\begin{proof}
At most $m$ pairwise disjoint events can each have measure at least $1/m$, so $\mathbb B$ is ccc. The sets that are pullbacks of Borel sets on countably many blocks form a $\sigma$-algebra containing the finite cylinders. Thus every Boolean value has such a representative in $L$.

For a name for a subset of $\omega$, take the Boolean value of membership of each $n$. The union of their supports is countable in $L$, and the corresponding indicator functions give a Borel reading of the name. For a real, apply this argument to its Dedekind cut and use a fixed default value off the set of valid codes.

In $L$, $\mathsf{GCH}$ gives $\mathfrak c^L=\aleph_1^L$ and $\kappa^{\aleph_0}=\kappa$. There are $\kappa$ countable supports and $\mathfrak c^L$ Borel codes per support. This bounds both $|\mathbb B|^L$ and the number of equivalence classes of real names by $\kappa$. Distinct blocks give distinct cylinder events, and for $i\ne j$ the event $r_i=r_j$ has measure zero. Hence $W$ has at least $\kappa$ reals. The ccc preserves cardinals, proving the stated equalities.
\end{proof}

In $W$ define
\begin{equation}\label{md:inner-model-definition}
 C_\alpha = \R^W \cap L[r_\alpha], \qquad \mathcal{C} = \langle C_\alpha : \alpha < \kappa \rangle, \qquad N = \HOD_{\R, \mathcal{C}}^W.
\end{equation}
Here $\OD_{\R,\mathcal C}^W$ consists of sets definable in $W$ from $\mathcal C$, finitely many ordinals, and a real coding finitely many real parameters. We put $x\in N$ if $\tc(\{x\})\subseteq\OD_{\R,\mathcal C}^W$. By reflection, a definition with a unique solution in $W$ has the same unique solution in some $V_\theta^W$ containing the parameters. Conversely, satisfaction over any such set is definable in $W$ using $\theta$. Thus both classes are definable from $\mathcal C$. Coding the rank, formula, and ordinal parameters by a single ordinal gives a class surjection definable in $W$ from $\mathcal C$,
\begin{equation}\label{md:definition-decoder}
 \operatorname{Dec} : \Ord \times \R^W \longrightarrow N,
\end{equation}
where $\operatorname{Dec}(c,r)$ is the unique solution in the coded rank segment, provided it exists and belongs to $N$. In all other cases the value is $\varnothing$.

\begin{proposition}\label{md:inner-zf}
The class $N$ is a transitive inner model of $\mathsf{ZF}$ satisfying
\[
 L \subseteq N, \qquad \R^N = \R^W, \qquad \mathcal{C} \in N.
\]
\end{proposition}

\begin{proof}
Every real belongs to $N$ by its usual coding, and the canonical well-order of $L$ makes every constructible set ordinal-definable in $W$. Thus $L\subseteq N$. Each $C_\alpha$ is definable from $\mathcal C$ and $\alpha$, and all its elements are reals. The ordered pairs forming $\mathcal C$ add only finitely many definable set operations, so $\mathcal C\in N$.

Transitivity gives Extensionality and Foundation. The empty set and $\omega$ belong to $L$, and $N$ is closed under pairing and union. For Separation and Replacement, relativize the defining formula to $N$ and substitute definitions for its finitely many parameters. The resulting subset or image exists in $W$, belongs to $\OD_{\R,\mathcal C}^W$, and has all its elements in $N$. Hence it belongs to $N$. The same argument applies to $\mathcal P^W(x)\cap N$ for each $x\in N$, giving Power Set in $N$.
\end{proof}

\begin{lemma}\label{md:ordinal-sequence-coding}
Every sequence of ordinals $\sigma:\omega\to\Ord$ in $W$ is definable there from a real and ordinal parameters.
\end{lemma}

\begin{proof}
Choose a name for $\sigma$ forced by $1_{\mathbb B}$ to be an ordinal sequence, using a default sequence off a suitable condition in $G$. In $L$ choose, for each $n$, a countable maximal antichain deciding its $n$th value. All the possible values together form a countable set $A\in L$ containing $\ran(\sigma)$. Fix a surjection $e:\omega\to A$ in $L$. It is ordinal-definable in $W$, and a real codes the function $k(n)=\min\{j:e(j)=\sigma(n)\}$. Now $\sigma=e\circ k$.
\end{proof}

\begin{proposition}\label{md:countable-closure}
Every sequence in $W$ of elements of $N$ indexed by $\omega$ belongs to $N$. Consequently,
\[
 N \models \mathsf{DC} \qquad \text{and} \qquad (\R^\omega)^N = (\R^\omega)^W.
\]
\end{proposition}

\begin{proof}
Given $(x_n)_{n<\omega}$ in $W$ with $x_n\in N$, let $c_n$ be the least ordinal with $\operatorname{Dec}(c_n,r)=x_n$ for some real $r$. In $W$, use Choice to select a witnessing $r_n$ for each $n$. One real codes $(r_n)_{n<\omega}$, and Lemma~\ref{md:ordinal-sequence-coding} supplies a definition of $(c_n)_{n<\omega}$ from a real and ordinals. Hence $n\mapsto\operatorname{Dec}(c_n,r_n)$ belongs to $\OD_{\R,\mathcal C}^W$. Its graph consists of ordered pairs in $N$, so the sequence lies in $N$.

If $R\in N$ is serial on a nonempty $Y\in N$, it remains serial in $W$. An $R$-chain obtained by $\mathsf{DC}$ in $W$ belongs to $N$ by the preceding argument. Applying countable closure to $\R^N=\R^W$ gives the second assertion.
\end{proof}

\subsection{The lower bound on internal subsets of the reals}
\label{md:many-subsets}

The indexing of $\mathcal C$ lets us recover each constructible subset of $\kappa$ from a union of intermediate real fields.

\begin{lemma}\label{md:coordinate-independence}
For any distinct $\alpha, \beta < \kappa$, $r_\alpha \notin L[r_\beta]$.
\end{lemma}

\begin{proof}
Every member of $2^\Gamma\cap L[r_\beta]$ is $F(r_\beta)$ for a Borel map $F:2^\Gamma\to 2^\Gamma$ coded in $L$, by the one-block version of Lemma~\ref{md:random-supports}. For each such code, independence and the atomless law of $r_\alpha$ give $\mu\{z:r_\alpha(z)=F(r_\beta(z))\}=0$ by Fubini's theorem. The Boolean join over the ground-model set of codes is therefore zero.
\end{proof}

\begin{proposition}\label{md:power-lower-bound}
In the external universe $W$,
\[
 \bigl|\mathcal{P}^N(\R)\bigr|^W = \kappa^+.
\]
\end{proposition}

\begin{proof}
For $T\in\mathcal P(\kappa)^L$, Replacement and Union in $N$ give
\[
 A_T = \bigcup_{\alpha \in T} C_\alpha \in \mathcal{P}^N(\R),
\]
since $T,\mathcal C\in N$. By Lemma~\ref{md:coordinate-independence} and the inverse of $\iota$, we have $\iota(r_\alpha)\in A_T$ exactly when $\alpha\in T$. Thus $T\mapsto A_T$ is injective. By $\mathsf{GCH}$ in $L$ and cardinal preservation, $|\mathcal P(\kappa)^L|^W=\kappa^+$. For the reverse bound, a name for a subset of $\kappa$ is determined up to equivalence by $\kappa$ Boolean values. In $L$ there are $\kappa^\kappa=2^\kappa=\kappa^+$ such tables. Since $|\R^W|^W=\kappa$, even $\mathcal P^W(\R)$ has size at most $\kappa^+$ in $W$.
\end{proof}

\begin{remark}\label{md:generic-parameter}
A transposition of distinct primary blocks changes $\mathcal C$ by Lemma~\ref{md:coordinate-independence}. Two other families of ground-model permutations fix its name with Boolean value one.
\begin{enumerate}
 \item Permuting the bits within each block preserves each $L[r_\alpha]$. We use these permutations for the spectral gap.
 \item Permuting the auxiliary blocks in $J$ fixes every primary configuration. We use these permutations to prove $\mathsf{F}$.
\end{enumerate}
\end{remark}

\section{A uniform spectral gap relative to a fixed support}
\label{sp:section-gap}

The analysis in Sections~\ref{sp:section-gap} and~\ref{sp:section-states} takes place in $L$. We seek an estimate independent of the countable set of blocks on which the action is trivial.

Fix a countable $S\subseteq I$. Write $Z_S=2^{S\times\Gamma}$ and let $\mu_S$ be its product measure. For $g\in\Gamma$, define $\theta_g:Z\to Z$ by
\[
 (\theta_g z)(i, h) =
 \begin{cases}
  z(i, h), & \text{if } i \in S,\\
  z(i, g^{-1}h), & \text{if } i \in I \setminus S.
 \end{cases}
\]
The map $\theta_g$ preserves $\mu$ and induces an automorphism of $\mathbb B$ and, recursively, of names. On functions it acts by $(gf)(z)=f(\theta_{g^{-1}}z)$. Each shifted configuration is obtained from the original by a constructibly coded bijection with constructibly coded inverse. Thus the shift preserves every intermediate extension $L[r_\alpha]$, and
\begin{equation}\label{sp:C-invariant}
 1_{\mathbb{B}} \Vdash g\dot{\mathcal{C}} = \dot{\mathcal{C}} \qquad \text{for all } g \in \Gamma.
\end{equation}

Let $\rho(\{n\})=2^{-n-1}$ on $\N=\{0,1,\ldots\}$ and $\nu=\rho\otimes\mu$. Extend the action trivially on $\N$. Consider the real algebras
\[
 D = L^\infty(\N \times Z, \nu), \qquad D_S = L^\infty(\N \times Z_S, \rho \otimes \mu_S),
\]
where we identify $D_S$ with its pullback in $D$. Let $E_S:D\to D_S$ integrate out the factor $Z_{I\setminus S}$, and let $P_S$ be the corresponding orthogonal projection on $L^2(\nu)$. Both operators retain the $\N$-coordinate.

\begin{lemma}[Uniform relative spectral gap]\label{sp:spectral-gap}
For every $u \in L^2(\N \times Z, \nu)$,
\begin{equation}\label{sp:gap-inequality}
 (4 - 2\sqrt{3})\|u - P_S u\|_2^2 \;\le\; \|au - u\|_2^2 + \|bu - u\|_2^2.
\end{equation}
\end{lemma}

\begin{proof}
On the tail factor $Z_{I \setminus S}$, the Walsh characters indexed by finite subsets $A \subseteq (I \setminus S) \times \Gamma$,
\[
 w_A(z) = \prod_{(i,h) \in A} (-1)^{z(i,h)},
\]
form an orthonormal basis of $L^2(Z_{I\setminus S})$ by density of finite-cylinder functions. We have $w_\varnothing=1$ and $g w_A=w_{gA}$. If $gA=A$ for $A\ne\varnothing$, some positive power $g^m$ fixes an element $(i,h)$ of $A$. Then $g^mh=h$, so $g=e$ since $F_2$ is torsion-free. Each nonconstant orbit therefore spans a copy of the left regular representation $\lambda$ on $\ell^2(\Gamma)$, and their orthogonal sum is the complement of the constants.

Let $K=\lambda(a)+\lambda(a^{-1})+\lambda(b)+\lambda(b^{-1})$, the adjacency operator of the $4$-regular Cayley tree. Orient the tree toward one end, so each vertex has one parent and three children. For finitely supported $v$, sum $2|v(p)v(c)|\le |v(p)|^2/\sqrt{3}+\sqrt{3}\,|v(c)|^2$ over parent--child edges $(p,c)$. This gives
\[
 |\langle K v, v \rangle| \;\le\; 2\sqrt{3}\,\|v\|_2^2,
\]
since each vertex contributes $3/\sqrt{3}+\sqrt{3}=2\sqrt{3}$ times its squared value. Thus
\[
 \|\lambda(a)v-v\|_2^2+\|\lambda(b)v-v\|_2^2
 =4\|v\|_2^2-\langle Kv,v\rangle
 \ge (4-2\sqrt{3})\|v\|_2^2.
\]
The estimate extends by density to $\ell^2(\Gamma)$ and by orthogonal sums to the complement of the constants on the tail. Tensoring with the trivial representation on $L^2(\N\times Z_S)$ gives the same bound on $(\ran P_S)^\perp$. Apply it to $u-P_Su$ and use $gP_Su=P_Su$ to obtain \eqref{sp:gap-inequality}.
\end{proof}

\section{Invariant states and conditional expectation}
\label{sp:section-states}

The spectral gap controls square-integrable functions. The states we need may be singular, even on the fixed $\N$-coordinate. We approximate them by densities whose square roots are almost invariant and then apply Lemma~\ref{sp:spectral-gap}.

A \emph{state} on $D$ is a positive linear functional $m:D\to\R$ with $m(1)=1$. It is \emph{normal} if $m(x)=m_h(x)=\int xh\,d\nu$ for a probability density $h\in L^1(\nu)$. The following argument adapts the spectral-gap method of \cite[Theorem~2.2]{LiNg} to a fixed factor.

\begin{proposition}[Factorization of invariant states]\label{sp:state-factorization}
Every $\Gamma$-invariant state $m$ on $D$ satisfies
\begin{equation}\label{sp:state-factor}
 m = m \circ E_S.
\end{equation}
\end{proposition}

\begin{proof}
Normal states are weak-star dense in the state space. Otherwise Hahn--Banach separation from their convex weak-star closure would give a state $m$ and an $x\in D$ with
\[
 m(x) > \sup\left\{\int x h\,d\nu : h \in L^1(\nu),\; h \ge 0,\; \int h\,d\nu = 1\right\} = \operatorname{ess\,sup} x,
\]
contrary to positivity and normalization. The supremum follows by taking normalized indicators of sets where $x$ approaches its essential supremum. Choose a net $(h_j)_{j\in A}$ of probability densities with $m_{h_j}\to m$ weak-star.

For $g \in \{a, b\}$ and every $x \in D$, $\Gamma$-invariance of $m$ gives
\[
 \int x(gh_j - h_j)\,d\nu = \int (g^{-1}x)h_j\,d\nu - \int x h_j\,d\nu \longrightarrow m(g^{-1}x) - m(x) = 0,
\]
so the pair $(ah_j-h_j,bh_j-h_j)$ converges weakly to zero in $L^1(\nu)\oplus_1 L^1(\nu)$. The weak and norm closures of a convex set coincide. Thus, for every $j_0\in A$ and $\varepsilon>0$, a finite convex combination $h_{j_0,\varepsilon}$ of the $h_j$ with $j\ge j_0$ satisfies
\[
 \|a h_{j_0,\varepsilon} - h_{j_0,\varepsilon}\|_1 + \|b h_{j_0,\varepsilon} - h_{j_0,\varepsilon}\|_1 < \varepsilon.
\]
Direct these pairs by increasing $j_0$ and decreasing $\varepsilon$. Convex combinations of tails preserve the weak-star limit of the states. Relabeling the new net, we have $m_{h_j}\to m$ weak-star and $\|gh_j-h_j\|_1\to0$ for $g=a,b$.

Put $u_j=\sqrt{h_j}$, so $\|u_j\|_2=1$. For $g=a,b$ we have $\|gu_j-u_j\|_2^2\le\|gh_j-h_j\|_1\to0$. Setting $v_j=P_Su_j$, Lemma~\ref{sp:spectral-gap} gives $\|u_j-v_j\|_2\to0$. Since $\|v_j\|_2\le1$, Cauchy--Schwarz gives
\begin{equation}\label{sp:square-root-estimate}
 \|h_j - v_j^2\|_1 = \|u_j^2 - v_j^2\|_1 \le \|u_j - v_j\|_2 \|u_j + v_j\|_2 \le 2\|u_j - v_j\|_2 \longrightarrow 0.
\end{equation}
For $x\in D$, conditioning on $\N\times Z_S$ gives $\int(x-E_Sx)v_j^2\,d\nu=0$, first for bounded truncations of $v_j^2$ and then by $L^1$ convergence. Hence \eqref{sp:square-root-estimate} gives
\[
 \left|\int (x - E_S x)h_j\,d\nu\right| \le \|x - E_S x\|_\infty \|h_j - v_j^2\|_1 \le 2\|x\|_\infty \|h_j - v_j^2\|_1 \longrightarrow 0,
\]
and the weak-star limit gives $m(x)=m(E_Sx)$.
\end{proof}

\section{Functional names and recovery from local integrals}
\label{sp:section-names}

For a name $\dot\phi$ for a state on $\ell^\infty(\N)$, averaging the output at a random input gives a scalar. Varying the input over its restrictions to events recovers every local integral of the output. This determines the output up to almost-everywhere equality and, as we show below, the functional up to Boolean equivalence. Proposition~\ref{sp:state-factorization} will therefore let us recover an invariant name from the state on $D_S$ alone.

Let $\dot X$ be the canonical name for $\ell^\infty(\N)$. A \emph{positive normalized functional} on $\dot X$ is a positive linear map sending $\ind$ to $1$. Its norm is $1$.

\begin{lemma}[Invariant names for internal functionals]\label{sp:invariant-names}
Every positive normalized functional $\phi\in N$ on $X=\ell^\infty(\N)^W$ has a name $\dot\phi$ with $\dot\phi^G=\phi$ and a countable $S\subseteq I$ in $L$ such that, for the action fixing $S$,
\begin{align}
 1_{\mathbb{B}} &\Vdash \text{``}\dot{\phi} \text{ is a positive normalized functional on } \dot{X}\text{''}, \label{sp:name-global}\\
 1_{\mathbb{B}} &\Vdash g\dot{\phi} = \dot{\phi} \qquad \text{for all } g \in \Gamma. \label{sp:name-invariant}
\end{align}
\end{lemma}

\begin{proof}
By Proposition~\ref{md:countable-closure}, $N$ and $W$ have the same $X$ and agree on whether a given graph in $N$ defines a positive normalized functional. Fix a formula defining $\phi$ uniquely in $W$ from $\mathcal C$, ordinals, and one real $r$. Choose a name for $r$ with countable ground-model support $S$. By the maximum principle in $L$, take $\dot\phi$ to be the unique solution of this formula when it exists and is a positive normalized functional on $\dot X$, and the coordinate evaluation $\delta_0(x)=x_0$ otherwise. This yields \eqref{sp:name-global} and $\dot\phi^G=\phi$. The action fixes all parameters up to Boolean equivalence by the choice of $S$ and \eqref{sp:C-invariant}. The default is parameter-free, so forcing symmetry and uniqueness give \eqref{sp:name-invariant}.
\end{proof}

Work in $L$. Since each $\rho(\{n\})$ is positive, an element $x\in D$ is a uniformly essentially bounded sequence $(x_n)$ of measurable functions on $Z$, modulo almost-everywhere equality. Their Borel readings define a name $\dot x$ with $1_{\mathbb B}\Vdash\|\dot x\|_\infty\le\|x\|_\infty$. Conversely, for a name forced into the unit ball of $\dot X$, read each coordinate by Lemma~\ref{md:random-supports} and truncate to $[-1,1]$. These readings give a unique element of the unit ball of $D$ because equality of real names with Boolean value one is equality almost everywhere. In particular, for $\dot\phi$ satisfying \eqref{sp:name-global}, the real name $\dot\phi(\dot x)$ has a unique representative class
\[
 Y_{\dot{\phi}, x} \in L^\infty(Z, \mu), \qquad \|Y_{\dot{\phi}, x}\|_\infty \le \|x\|_\infty.
\]
Define the \emph{averaged state} in $L$ by
\begin{equation}\label{sp:averaged-state}
 m_{\dot{\phi}}(x) = \int_Z Y_{\dot{\phi}, x}\,d\mu \qquad (x \in D).
\end{equation}

\begin{lemma}[Factorization of the averaged state]\label{sp:averaged-state-lemma}
For $\dot\phi$ satisfying \eqref{sp:name-global}, $m_{\dot\phi}$ is a state on $D$. Under \eqref{sp:name-invariant} it is $\Gamma$-invariant and
\begin{equation}\label{sp:averaged-factorization}
 m_{\dot{\phi}} = \bigl(m_{\dot{\phi}}|_{D_S}\bigr) \circ E_S.
\end{equation}
\end{lemma}

\begin{proof}
For $s,t\in\R^L$, forced linearity gives $Y_{\dot\phi,tx+sy}=tY_{\dot\phi,x}+sY_{\dot\phi,y}$ almost everywhere. Likewise $Y_{\dot\phi,1}=1$ and $Y_{\dot\phi,x}\ge0$ for $x\ge0$. Integration gives a state. Under \eqref{sp:name-invariant}, forcing symmetry gives $Y_{\dot\phi,gx}=gY_{\dot\phi,x}$. Since the action preserves $\mu$, the state is invariant. Now apply Proposition~\ref{sp:state-factorization}.
\end{proof}

\begin{lemma}[Local integrals determine the full name]\label{sp:name-recovery}
Suppose $\dot\phi$ satisfies \eqref{sp:name-global}. For $B\in\mathbb B$ and $x\in D$,
\begin{equation}\label{sp:local-integrals}
 m_{\dot{\phi}}(\ind_B x) = \int_B Y_{\dot{\phi}, x}\,d\mu.
\end{equation}
Consequently, if $\dot\psi$ also satisfies \eqref{sp:name-global} and $m_{\dot\phi}=m_{\dot\psi}$, then $1_{\mathbb B}\Vdash\dot\phi=\dot\psi$. For names also satisfying \eqref{sp:name-invariant} with the same $S$, equality of the restrictions to $D_S$ suffices by \eqref{sp:averaged-factorization}.
\end{lemma}

\begin{proof}
The name for $\ind_B x$ agrees with $\dot x$ below $B$ and with $0$ below $\neg B$. Since $\dot\phi$ is forced to vanish at zero, $Y_{\dot\phi,\ind_B x}=\ind_B Y_{\dot\phi,x}$ almost everywhere. Integration proves \eqref{sp:local-integrals}.

If the states agree, the difference $Y_{\dot\phi,x}-Y_{\dot\psi,x}$ has integral zero over every event. Thus $1_{\mathbb B}\Vdash\dot\phi(\dot x)=\dot\psi(\dot x)$ for each $x\in D$. If some nonzero $b$ forced the functionals to differ, the maximum principle would give a name below $b$ for a unit-ball vector distinguishing them. Mix this name with zero on $\neg b$. The result is equivalent to $\dot x$ for some $x$ in the unit ball of $D$, a contradiction. The last assertion follows from \eqref{sp:averaged-factorization}.
\end{proof}

\begin{remark}[Set-theoretic selection of representatives]\label{sp:name-set}
In $L$, fix $S$ and let $\mathcal U,\mathcal V$ be the unit balls of $D$ and $L^\infty(Z,\mu)$, respectively. By Separation in $\mathcal V^{\mathcal U}$, the tables $x\mapsto Y_{\dot\phi,x}$ realized by names satisfying \eqref{sp:name-global}--\eqref{sp:name-invariant} form a set. Collection and Choice in $L$ give one representative name per table. By the unit-ball argument in Lemma~\ref{sp:name-recovery}, these tables distinguish all the Boolean-equivalence classes in question.
\end{remark}

\section{The external cardinality of the full internal dual}
\label{sp:section-count}

\begin{proposition}\label{sp:positive-count}
The set of positive normalized functionals on $X$ belonging to $N$ has external cardinality at most $\kappa$ in $W$.
\end{proposition}

\begin{proof}
Work in $L$. For countable $S$, every element of $D_S$ has a Borel representative on the standard Borel space $\N\times Z_S$, so $|D_S|^L\le\mathfrak c^L=\aleph_1^L$. The number of possible restrictions $m_{\dot\phi}|_{D_S}:D_S\to\R^L$ is at most
\begin{equation}\label{sp:restriction-count}
 (\mathfrak{c}^L)^{\mathfrak{c}^L} = 2^{\aleph_1^L} = \aleph_2^L = \kappa,
\end{equation}
while $\mathsf{GCH}$ in $L$ gives
\begin{equation}\label{sp:support-count}
 |[I]^{\le \aleph_0}|^L \le \kappa^{\aleph_0} = \kappa.
\end{equation}
Equations \eqref{sp:restriction-count} and \eqref{sp:support-count}, together with Lemma~\ref{sp:name-recovery} and Remark~\ref{sp:name-set}, give a set in $L$ of at most $\kappa$ representative names for all classes satisfying \eqref{sp:name-global} and \eqref{sp:name-invariant} for some countable $S$. Lemma~\ref{sp:invariant-names} shows that their evaluations at $G$ include every positive normalized functional in $N$.
\end{proof}

To pass from states to the full dual inside $N$, we use the Riesz--Kantorovich formula. Its proof requires only $\mathsf{ZF}$.

\begin{lemma}[Jordan decomposition on $\ell^\infty(\N)$]\label{sp:Jordan}
In $\mathsf{ZF}$, every bounded linear functional $\phi$ on $\ell^\infty(\N)$ is a difference $\phi^+-\phi^-$ of bounded positive linear functionals canonically defined from $\phi$.
\end{lemma}

\begin{proof}
For $x\ge0$ put $p(x)=\sup\{\phi(y):0\le y\le x\}$. This lies in $[0,\|\phi\|\|x\|_\infty]$ and is positively homogeneous. If $0\le y\le x+z$ with $x,z\ge0$, write $y_1=\min(y,x)$ and $y_2=y-y_1$. Then $0\le y_1\le x$ and $0\le y_2\le z$, so $p(x+z)\le p(x)+p(z)$. Conversely, adding any two admissible vectors and taking the two suprema gives the reverse inequality.

Additivity makes $p(u)-p(v)$ independent of the decomposition $x=u-v$ with $u,v\ge0$, since $u-v=u'-v'$ implies $u+v'=u'+v$. This defines a linear functional $\phi^+$ extending $p$. For $x\ge0$ we have $p(x)\ge\phi(x)$, so $\phi^-=\phi^+-\phi$ is positive as well. Both are bounded because $|f(x)|\le f(\ind)\|x\|_\infty$ for every positive linear functional $f$.
\end{proof}

\begin{theorem}[External size of the internal dual]\label{sp:full-dual-count}
For $N = \HOD_{\R, \mathcal{C}}^W$ and $X = \ell^\infty(\N)^W$,
\begin{equation}\label{sp:dual-cardinality}
 \bigl|(X^*)^N\bigr|^W = \kappa.
\end{equation}
\end{theorem}

\begin{proof}
Apply Lemma~\ref{sp:Jordan} in $N$. Each nonzero positive functional $f$ has $f(\ind)>0$, so it is a positive scalar multiple of the state $f/f(\ind)$ in $N$. Since $|\R^W|^W=\kappa$, Proposition~\ref{sp:positive-count} bounds the number of differences of two such multiples, allowing zero, by $\kappa$ in $W$. Conversely, the functionals $x\mapsto t x_0$ for $t\in\R^N=\R^W$ give the lower bound.
\end{proof}

\section{Lifting functionals through random forcing}
\label{rn:section}

A Banach limit in $L$ acts on ground-model sequences. To obtain one on all of $X^W$ that belongs to $N$, we give the Radon--Nikodym lifting of \cite[Theorem~13.4 and Proposition~13.5]{Sun}. For the related Solovay-measure construction for ultrafilters, see \cite[\S4.3]{BNSRandom}.

In this section let $V\models\mathsf{ZFC}$ and let $W=V[G]$ be an extension by the random measure algebra of $2^{\theta\times\omega}$. Put $X^V=\ell^\infty(\N)^V$, $X^W=\ell^\infty(\N)^W$, and $K_m=[-m,m]^\N$ for integers $m\ge1$. We interpret ground-model Borel codes anew in $W$. For a Borel probability $\mu$ on $K_m$ in $V$, a point $x\in K_m^W$ is \emph{$\mu$-random over $V$} if it avoids every $\mu$-null Borel set coded in $V$.

Every $x\in K_m^W$ is random for some such $\mu$. Read its coordinates by ground-model Borel maps, extending the name by zero off a condition in $G$ forcing membership in $K_m$. Truncate the readings to $[-m,m]$ and push the product measure forward by their joint map. The preimage of any coded null set for this law is a coded null event, which the generic avoids. The same argument works for finite tuples of bounded scalars and vectors in their respective intervals and cubes. More generally, if $z$ is $\rho$-random over $V$ and $g$ is a Borel map coded in $V$, then $g(z)$ is $g_*\rho$-random over $V$.

\begin{lemma}\label{rn:density}
Work in $V$. Let $\varphi\in(X^V)^*$, $M=\|\varphi\|$, and let $\mu$ be a Borel probability on $K_m$. For Borel $A\subseteq K_m$ put
\[
 v_A = \left(\int_A x_n\,d\mu(x)\right)_{n \in \N} \in X^V, \qquad \nu_{\varphi, \mu}(A) = \varphi(v_A).
\]
Then $\nu_{\varphi,\mu}$ is a countably additive signed measure with $|\nu_{\varphi,\mu}|(A)\le mM\mu(A)$. It has a Borel Radon--Nikodym density $h_{\varphi,\mu}$ bounded everywhere by $mM$ in absolute value. For every bounded Borel function $w:K_m\to\R$,
\begin{equation}\label{rn:weighted}
 \varphi\left(\left(\int_{K_m} w(x) x_n\,d\mu(x)\right)_{n \in \N}\right) = \int_{K_m} w(x) h_{\varphi, \mu}(x)\,d\mu(x).
\end{equation}
\end{lemma}

\begin{proof}
We have $\|v_A\|_\infty\le m\mu(A)$. For disjoint Borel sets $A_j$,
\[
 \left\|v_{\bigcup_j A_j}-\sum_{j<k}v_{A_j}\right\|_\infty
 \le m\mu\left(\bigcup_{j\ge k}A_j\right)\longrightarrow0.
\]
Continuity of $\varphi$ gives countable additivity. Summing $|\nu_{\varphi,\mu}(B)|\le mM\mu(B)$ over finite partitions gives the variation bound. Apply the Radon--Nikodym theorem in $V$ and truncate a Borel version of the density to $[-mM,mM]$. Identity \eqref{rn:weighted} holds for simple functions by linearity and extends by uniform approximation, since the vector of integrals varies by at most $m\|\Delta w\|_\infty$ in norm.
\end{proof}

\begin{lemma}\label{rn:naturality}
In $V$, let $(Z_0,\rho)$ be a standard Borel probability space, $g:Z_0\to K_m$ a Borel map, and $\mu=g_*\rho$. Then $h_{\varphi,\mu}\circ g$ is a density with respect to $\rho$ of the signed measure $A\mapsto\varphi((\int_A g_n\,d\rho)_{n\in\N})$.
\end{lemma}

\begin{proof}
For Borel $A \subseteq Z_0$, put $\xi_A = g_*(\rho|_A) \le \mu$ and fix a Borel version of $w_A = d\xi_A/d\mu \in [0,1]$. By \eqref{rn:weighted} and change of variables,
\[
 \begin{aligned}
 \varphi\left(\left(\int_A g_n\,d\rho\right)_n\right)
 &=\varphi\left(\left(\int_{K_m} w_A(x)x_n\,d\mu(x)\right)_n\right)\\
 &=\int_{K_m} w_Ah_{\varphi,\mu}\,d\mu
 =\int_A (h_{\varphi,\mu}\circ g)\,d\rho.
 \end{aligned}
\]
As in \eqref{rn:weighted}, by linearity and uniform approximation the identity also holds with $\ind_A$ on both sides replaced by any bounded Borel weight on $Z_0$.
\end{proof}

\begin{lemma}\label{rn:consistency}
If $x\in X^W$ is random over $V$ for two ground-model probabilities $\mu,\eta$ on possibly different cubes, then $h_{\varphi,\mu}^W(x)=h_{\varphi,\eta}^W(x)$ for any Borel versions coded in $V$.
\end{lemma}

\begin{proof}
Regard both laws as probabilities on a common larger cube $K_q$, extending densities by zero outside their original cubes. Put $\lambda=(\mu+\eta)/2$ and choose a Borel version $w=d\mu/d\lambda$ in $[0,2]$. By \eqref{rn:weighted}, for each Borel $A\subseteq K_q$,
\[
 \nu_{\varphi, \mu}(A) = \varphi\left(\left(\int_A w x_n\,d\lambda\right)_{n \in \N}\right) = \int_A w h_{\varphi, \lambda}\,d\lambda = \int_A h_{\varphi, \lambda}\,d\mu,
\]
so $h_{\varphi,\mu}=h_{\varphi,\lambda}$ off a $\mu$-null Borel set coded in $V$. The point $x$ avoids this set and the corresponding $\eta$-null exceptional set. It also avoids the coded null sets on which different ground-model versions disagree.
\end{proof}

For a fixed $\varphi$, the ground-model family of laws and density codes is a set. Randomness for a given law can be tested against its ground-model set of null codes. Hence Lemma~\ref{rn:consistency} defines a map $\widehat\varphi:X^W\to\R^W$ in $W$ by
\begin{equation}\label{rn:definition}
 \widehat{\varphi}(x) = h_{\varphi, \mu}^W(x)
\end{equation}
for any ground-model law $\mu$ on a cube for which $x$ is random over $V$.

\begin{theorem}\label{rn:lift}
For every $\varphi \in (X^V)^*$, the map $\widehat{\varphi} : X^W \to \R^W$ is a bounded $\R^W$-linear functional satisfying $\widehat{\varphi}|_{X^V} = \varphi$ and $\|\widehat{\varphi}\| = \|\varphi\|$. The lifting $\varphi \mapsto \widehat{\varphi}$ is an $\R^V$-linear isometry that preserves positivity, normalization, shift invariance, and vanishing on $c_0(\N)$.
\end{theorem}

\begin{proof}
Fix $a\in\R^W$ and $x,y\in X^W$. Choose an integer $m$ bounding $|a|,\|x\|_\infty,\|y\|_\infty$ and a law $\rho$ in $V$ on $[-m,m]\times K_m\times K_m$ for which $(a,x,y)$ is random. On this product let $t,u,v$ denote the coordinate maps and put $w=tu+v$, taking values in $K_{m^2+m}$. For $g=u,v,w$, put $H_g=h_{\varphi,g_*\rho}\circ g$. In $V$, Lemma~\ref{rn:naturality} with the bounded weights $t\ind_A$ and $\ind_A$ gives
\[
 \int_A H_w\,d\rho
 =\varphi\left(\left(\int_A(tu_n+v_n)\,d\rho\right)_n\right)
 =\int_A(tH_u+H_v)\,d\rho
\]
for every Borel $A$. Thus $H_w=tH_u+H_v$ off a coded $\rho$-null set. Evaluating at $(a,x,y)$ and using the pushforward laws in \eqref{rn:definition} gives $\widehat\varphi(ax+y)=a\widehat\varphi(x)+\widehat\varphi(y)$.

For $x\in X^V$ use the Dirac mass $\delta_x$ to obtain $\widehat\varphi(x)=\varphi(x)$. For $\|x\|_\infty\le1$ use a law on $K_1$. Lemma~\ref{rn:density} gives $|\widehat\varphi(x)|\le\|\varphi\|$, proving equality of the norms. For $\varphi,\psi\in(X^V)^*$ and $s,t\in\R^V$, uniqueness of densities gives
\[
 h_{s\varphi+t\psi,\mu}=s h_{\varphi,\mu}+t h_{\psi,\mu}
 \quad\text{$\mu$-almost everywhere}.
\]
A $\mu$-random point avoids the coded exceptional set. This proves $\R^V$-linearity of the lifting.

If $\varphi$ is positive and $x\ge0$, use a law supported on $[0,m]^\N$ by truncating the readings to that cube. Then $\nu_{\varphi,\mu}\ge0$, so the lifted value is nonnegative. Normalization follows from $\ind\in X^V$. If $\varphi$ vanishes on $c_0(\N)^V$, its lift vanishes on every $e_n$, hence on $c_0(\N)^W$ by linearity and continuity. Finally, if $\varphi\circ\sigma=\varphi$, then $\sigma$ commutes with the coordinate integrals in Lemma~\ref{rn:naturality}. Thus $h_{\varphi,\sigma_*\mu}\circ\sigma$ and $h_{\varphi,\mu}$ are densities of the same measure. Evaluation at a $\mu$-random point gives $\widehat\varphi(\sigma x)=\widehat\varphi(x)$.
\end{proof}

\begin{proposition}\label{rn:definability}
When $V = L$, the graph of $\widehat{\varphi}$ is ordinal-definable in $W$ and belongs to $\HOD_\R^W$ for every $\varphi \in (X^L)^*$.
\end{proposition}

\begin{proof}
The index of $\varphi$ in the canonical well-order of $L$ defines $\varphi$ in $W$. In $L$ choose the $<_L$-least Borel code for each density. The class $L$ is definable in $W$, so one can quantify over constructible laws and their constructible null codes and evaluate the selected density codes in $W$. Thus \eqref{rn:definition} defines the graph from an ordinal alone. Each pair in it consists of a real sequence and a real, and its transitive closure is hereditarily definable from real and ordinal parameters. Hence $\widehat\varphi\in\HOD_\R^W$.
\end{proof}

\begin{corollary}\label{rn:Banach-limit}
In any random forcing extension $W$ of $L$, $\HOD_\R^W$ contains a Banach limit on $X^W$.
\end{corollary}

\begin{proof}
In $L$, extend the ordinary limit on convergent sequences by Hahn--Banach with the sublinear majorant $p(x)=\limsup_{k\to\infty}k^{-1}\sum_{n<k}x_n$. The extension $b$ is positive since $p(-x)\le0$ for $x\ge0$, and shift-invariant since $p(\pm(x-\sigma x))=0$. Theorem~\ref{rn:lift} and Proposition~\ref{rn:definability} now give the Banach limit $\widehat b\in\HOD_\R^W$.
\end{proof}

\section{Banach limits and Freiling's principle}
\label{md:null-section}

\begin{proposition}\label{md:banach-limit}
The inner model $N = \HOD_{\R,\mathcal{C}}^W$ satisfies $\BL$.
\end{proposition}

\begin{proof}
Corollary~\ref{rn:Banach-limit} supplies a Banach limit on $\ell^\infty(\N)^W$ in $\HOD_\R^W\subseteq N$. By Propositions~\ref{md:inner-zf} and~\ref{md:countable-closure}, $N$ shares all reals and real sequences with $W$, so the defining properties of this functional are absolute.
\end{proof}

\begin{proposition}\label{md:freiling}
The inner model $N = \HOD_{\R,\mathcal{C}}^W$ satisfies $\mathsf{F}$.
\end{proposition}

\begin{proof}
Let $f\in N$ satisfy the premise of Definition~\ref{intro:F} in $N$. The models $N$ and $W$ agree on $[0,1]^\omega$, on real codes for null $G_\delta$ covers, and on membership in the coded sets. Thus the premise holds in $W$. Choose a formula defining $f$ in $W$ from $\mathcal C$, ordinals, and a real $r$. Take names $\dot r,\dot f$ and a condition $p\in G$ forcing that $\dot f$ is the unique solution and satisfies the premise. Let $S_0\subseteq I$ be a countable support in $L$ for both $p$ and $\dot r$.

In $L$ choose distinct $i_n\in J\setminus S_0$ for $n<\omega$. Read the bits of $r_{i_n}$ along a fixed enumeration of $\Gamma$ as a binary expansion, obtaining a name $\dot s_n$ for a uniform random point of $[0,1]$. Write $\dot s=(\dot s_n)_{n<\omega}$.

Fix $n$. By the maximum principle, take a name $\dot c$ for a real, using a default code off $p$, such that
\begin{equation}\label{md:cover-forcing}
 p \Vdash \text{``}\dot{f}(d_n(\dot{s})) \subseteq B_{\dot{c}} \text{ and } B_{\dot{c}} \text{ is a Lebesgue-null } G_\delta \text{ set''}.
\end{equation}
Let $T\in L$ be a countable block support for $\dot c$ as in Lemma~\ref{md:random-supports}. Since $J$ is uncountable in $L$, take $j\in J\setminus(S_0\cup T\cup\{i_m:m<\omega\})$. The transposition $\pi$ of $i_n$ and $j$ fixes $p$, $\dot r$, the ordinal parameters, and $d_n(\dot s)$ up to Boolean equivalence. It also fixes $\dot{\mathcal C}$ because both indices are auxiliary. By uniqueness, $p\Vdash\pi\dot f=\dot f$. Applying $\pi$ to \eqref{md:cover-forcing} yields
\begin{equation}\label{md:moved-cover}
 p \Vdash \text{``}\dot{f}(d_n(\dot{s})) \subseteq B_{\pi\dot{c}} \text{ and } B_{\pi\dot{c}} \text{ is a Lebesgue-null } G_\delta \text{ set''}.
\end{equation}
The support $\pi[T]$ omits $i_n$. Condition on all blocks except $i_n$. This determines $p$ and the moved code, while $\dot s_n$ still has the uniform law. For almost every configuration in $p$ the coded section is null by \eqref{md:moved-cover}. Membership in a coded $G_\delta$ set is Borel in the code and point, so Fubini's theorem gives
\[
 \mu\bigl(p\wedge\ldb\dot s_n\in B_{\pi\dot c}\rdb\bigr)=0.
\]
Thus $p\Vdash\dot s_n\notin\dot f(d_n(\dot s))$. The same $p$ works for every $n$. Hence $s=\dot s^G\in([0,1]^\omega)^W=([0,1]^\omega)^N$ witnesses $\mathsf{F}$ in $N$.
\end{proof}

\section{The hereditary-size cut}
\label{md:cut-section}

We apply Sun's hereditary-size cut \cite[Lemma~12.7]{Sun}. To prove Collection, we keep all witnesses obtainable with the least ordinal code for each input. The number of real parameters then bounds the number of witnesses per input.

\begin{lemma}[Definable hereditary-size cuts]\label{md:cut}
Let $W \models \mathsf{ZFC}$ and let $a \in W$ be a parameter such that $N_a = \HOD_{\R, a}^W$ is a transitive inner model of $\mathsf{ZF} + \mathsf{DC}$ containing $\R^W$. For every $W$-regular cardinal $\lambda > \mathfrak{c}^W$, the cut
\[
 M_\lambda = H_\lambda^W \cap N_a
\]
satisfies $\B$ and has the same individual subsets of $\R$ as $N_a$.
\end{lemma}

\begin{proof}
The set $M_\lambda$ is definable in $W$ from $a$ and $\lambda$ and is a subset of $N_a$, so $M_\lambda\in N_a$. It is transitive, contains $\varnothing$ and $\omega$, and is closed under pairing and union by the hereditary-size bound. This gives the elementary axioms, including Foundation. Relativize a formula to $M_\lambda$ and apply Separation in $N_a$. Any subset so formed of a member of $M_\lambda$ still has hereditary size below $\lambda$, proving full Separation.

For full Collection, assume
\begin{equation}\label{md:collection-hypothesis}
 M_\lambda \models \forall x \in u\,\exists y\,\vartheta(x, y, \vec{p})
\end{equation}
with $u,\vec p\in M_\lambda$. Use the class surjection $E:\Ord\times\R^W\to N_a$ defined in $W$ from $a$ as in \eqref{md:definition-decoder}. For $x\in u$ and an ordinal $\alpha$, put
\[
 V_{x,\alpha}=\{y\in M_\lambda:
   M_\lambda\models\vartheta(x,y,\vec p)
   \ \text{and}\ (\exists r\in\R^W)\ y=E(\alpha,r)\}.
\]
By \eqref{md:collection-hypothesis} there is a least $\alpha_x$ with $V_{x,\alpha_x}\ne\varnothing$. In $W$ form
\begin{equation}\label{md:all-real-witnesses}
 v=\bigcup_{x\in u}V_{x,\alpha_x}.
\end{equation}
The ordinals $\alpha_x$ need not lie below $\lambda$. We collect only the witnesses, so no bound on their definition codes is required. Since $v$ is definable from $a,\lambda,u,\vec p$ and $v\subseteq M_\lambda\subseteq N_a$, we have $v\in N_a$. Each $V_{x,\alpha_x}$ has size at most $\mathfrak c^W$ in $W$. Thus $|v|^W\le|u|^W\cdot\mathfrak c^W<\lambda$. Every $y\in v$ has hereditary size below $\lambda$, and regularity gives $|\tc(\{v\})|^W<\lambda$. Hence $v\in M_\lambda$ witnesses Collection.

For a serial relation in $M_\lambda$ on a nonempty $Y\in M_\lambda$, use $\mathsf{DC}$ in $N_a$. The resulting chain has hereditary size at most $\max(\aleph_0,|\tc(\{Y\})|^W)<\lambda$, so it lies in $M_\lambda$. Finally, $\mathcal P^{N_a}(\omega)=\mathcal P^W(\omega)$ has hereditary size $\mathfrak c^W<\lambda$, giving $\Pow(\omega)$. Each $A\in\mathcal P^{N_a}(\R)$ also has hereditary size at most $\mathfrak c^W$, hence lies in $M_\lambda$.
\end{proof}

Return to the extension of Section~\ref{md:setup}, where $\mathfrak c^W=\kappa$. Take $\lambda=(\kappa^+)^W$ and set
\begin{equation}\label{md:final-cut}
 M = H_{\kappa^+}^W \cap N.
\end{equation}

\begin{proposition}\label{md:cut-real-structure}
The cut $M$ satisfies $\B$ and shares $X=\ell^\infty(\N)$ with $N$ and $W$. In fact,
\[
 \R^M = \R^N = \R^W, \qquad (\R^\omega)^M = (\R^\omega)^N = (\R^\omega)^W.
\]
\end{proposition}

\begin{proof}
Apply Lemma~\ref{md:cut} with $a=\mathcal C$ using Propositions~\ref{md:inner-zf} and~\ref{md:countable-closure}. In $W$, the common set of real sequences has cardinality $\kappa^{\aleph_0}=\kappa$ and hereditary size $\kappa$. Hence it belongs to $M$, as does its subset $X$ defined by boundedness.
\end{proof}

\begin{theorem}\label{md:countermodel}
The cut $M = H_{\kappa^+}^W \cap N$ satisfies
\[
 M \models \B + \mathsf{F} + \BL + \Dual(\ell^\infty(\N)) + \neg\Pow(\R).
\]
\end{theorem}

\begin{proof}
Proposition~\ref{md:cut-real-structure} gives $M\models\B$. Put $D=(X^*)^N$. By Theorem~\ref{sp:full-dual-count}, $|D|^W=\kappa$. Each graph in $D$ is a subset of $X\times\R$, which has hereditary size $\kappa$ in $W$. Thus $|\tc(\{D\})|^W\le\kappa$, and the same bound holds for the vector operations and norm on $D$. All these sets belong to $M$. Since $M$ and $N$ agree on $X$ and $\R$, they agree on bounded linearity of each graph in $M$. Consequently $D=(X^*)^M$. The Banach limit from Proposition~\ref{md:banach-limit} belongs to $D\subseteq M$.

By Lemma~\ref{md:cut}, a power set of $\R$ in $M$ would equal $\mathcal P^N(\R)$. Its external size would then be $\kappa^+$ by Proposition~\ref{md:power-lower-bound}, contrary to the definition of $M$. Finally, the premise of $\mathsf{F}$ for $f\in M$ is absolute between $M$ and $N$ because they share all real sequences and codes for null covers. Proposition~\ref{md:freiling} gives a witness $s\in([0,1]^\omega)^N=([0,1]^\omega)^M$.
\end{proof}

\begin{corollary}\label{md:relative-consistency}
If $\mathsf{ZFC}$ is consistent, then so is $\B + \mathsf{F} + \BL + \Dual(\ell^\infty(\N)) + \neg\Pow(\R)$.
\end{corollary}

\begin{proof}
Pass to the constructible universe to obtain the relative consistency of $\mathsf{ZFC}+V=L$. The forcing argument for Theorem~\ref{md:countermodel} formalizes in the Boolean-valued universe over this theory.
\end{proof}

\begin{proposition}\label{md:CE}
The cut $M$ satisfies $\CE$. For every $A\in M$, the collection of all functions $\omega\to A$ in $M$ is a set in $M$.
\end{proposition}

\begin{proof}
Fix $A\in M$. By Proposition~\ref{md:countable-closure}, $(A^\omega)^N=(A^\omega)^W$. In $W$, $|A|\le\kappa$ gives $|A^\omega|\le\kappa^{\aleph_0}=\kappa$. Every sequence is a graph contained in $\omega\times A$, which has hereditary size at most $\kappa$. Thus $(A^\omega)^N$ has hereditary size at most $\kappa$ and belongs to $M$. By transitivity it contains precisely the sequences from $\omega$ to $A$ in $M$.
\end{proof}

\Needspace{13\baselineskip}
\part{Colored Random Coordinates}
\label{part:symmetric}

The second construction uses a partition of the random coordinates into $\tau$ uncountable color classes. Permutations within each class leave the family of colors fixed, so unions of classes encode $\tau^+$ sets of reals. Outside any countable support, the same permutations supply free $F_2$-orbits. The resulting spectral gap allows us to recover each positive contraction on $X$ from its evaluation operator on a countable support. We compare the symmetric model and its hereditary cut in Theorem~\ref{end:independence}.

\section{The colored symmetric extension}
\label{sy:setup}

Work over $V = L \models \mathsf{ZFC} + \mathsf{GCH}$ and set
\[
 \tau = \aleph_2^V, \qquad K = \omega_1^V, \qquad I = \tau \times K.
\]
For $i = (j, k) \in I$, we call $j < \tau$ its \emph{color}. For any $D \subseteq I$ in $V$, write $\Omega_D = 2^{D \times \omega}$ equipped with the fair-coin product measure $m_D$. On $\Omega_I$, let $\mathbb{A}$ denote the complete measure algebra of Baire events modulo $m_I$-null sets, and for countable $D \subseteq I$ in $V$, let $\mathbb{A}_D \subseteq \mathbb{A}$ be the complete subalgebra of events supported on $D$; every $b \in \mathbb{A}$ belongs to $\mathbb{A}_D$ for some countable $D \in V$. Force with $\mathbb{A} \setminus \{0\}$ to form $W = V[G]$, and denote by $r_i \in 2^\omega$ ($i \in I$) the resulting generic random reals.

\begin{lemma}\label{sy:random-cardinals}
In $V$, $|\mathbb{A}| = \tau$, $\tau^{\aleph_0} = \tau$, and $2^\tau = \tau^+$. The ccc forcing $\mathbb{A}$ preserves all cardinals, $\mathfrak{c}^W = \tau$, $(2^\tau)^W = \tau^+$, and distinct coordinates $i \neq i'$ yield distinct generic reals $r_i \neq r_{i'}$ with Boolean value one.
\end{lemma}

\begin{proof}
In $V$, GCH gives $\tau=2^{\aleph_1}$, hence $\tau^{\aleph_0}=\tau$ and $2^\tau=\tau^+$. There are at most $\tau$ countable supports and at most $2^{\aleph_0}$ Baire codes on each. Single-bit events give the reverse bound on $|\mathbb A|$. The measure algebra is ccc, so cardinals are preserved. The event that two distinct columns agree has measure zero. Thus $W$ has at least $\tau$ reals, and names given by sequences of Boolean values yield at most $\tau^{\aleph_0}$ reals and $\tau^\tau=2^\tau$ subsets of $\tau$, with both bounds computed in $V$. The ground-model subsets of $\tau$ supply the last lower bound.
\end{proof}

Let $\mathcal{G} \in V$ be the group of all color-preserving permutations $\pi$ of $I$ (satisfying $\pi(\{j\} \times K) = \{j\} \times K$ for all $j < \tau$) whose movement set $\{i \in I : \pi(i) \neq i\}$ is countable in $V$. Each $\pi \in \mathcal{G}$ acts measure-preservingly on $\Omega_I$ by permuting coordinate columns, inducing automorphisms of $\mathbb{A}$ and of all $\mathbb{A}$-names that satisfy $\pi\ldb \varphi(\vec{\sigma}) \rdb = \ldb \varphi(\pi\vec{\sigma}) \rdb$. For a countable set $C \subseteq I$ in $V$, set
\[
 \Fix(C) = \{\pi \in \mathcal{G} : \pi(i) = i \text{ for all } i \in C\}.
\]
The subgroups containing some $\Fix(C)$ form a normal filter, since conjugation takes $\Fix(C)$ to $\Fix(\pi[C])$ and intersection corresponds to union of supports. A countable $C\in V$ \emph{supports} a name if $\Fix(C)$ fixes the name itself. A name is hereditarily symmetric if it has a support and every name occurring in it is hereditarily symmetric. Write $\mathrm{HS}$ for this class and let
\[
 N = \{\sigma^G : \sigma \in \mathrm{HS}\}
\]
be the resulting symmetric extension. By \cite[Lemma~2.4 and Theorem~2.8]{Karagila}, $N$ is a transitive inner model of $\mathsf{ZF}$ with $V \subseteq N \subseteq W$.

\begin{lemma}\label{sy:group-size-and-reals}
In $V$, $|\mathcal{G}|^V \le \tau$. Moreover, $N$ and $W$ have the same subsets of $\omega$, reals, real sequences, and Banach space $X = \ell^\infty(\N)$.
\end{lemma}

\begin{proof}
In $V$ there are $\tau$ possible countable movement sets and at most $2^{\aleph_0}$ permutations on each. Every subset of $\omega$ in $W$ has a name of the form $\{(\check n,b_n):n\in\omega,\ b_n\ne0\}$. The union in $V$ of countable supports of the $b_n$ supports this name, whose subnames are fixed by all of $\mathcal G$. Thus $N$ contains every subset of $\omega$ in $W$. Coding real sequences by subsets of $\omega$ gives the remaining assertions.
\end{proof}

Fix a canonical Cantor injection $\iota : 2^\omega \hookrightarrow \R$. For each color $j < \tau$, set $R_j = \{\iota(r_{j,k}) : k \in K\}$. Because $\mathcal{G}$ preserves every color class setwise, the canonical names for each $R_j$ and for the sequence $(R_j)_{j < \tau}$ are fixed by the entire group $\mathcal{G}$ and have singleton-supported real subnames, hence belong to $\mathrm{HS}$.

\begin{proposition}\label{sy:real-subsets}
The sequence $(R_j)_{j < \tau}$ belongs to $N$, consists of nonempty pairwise disjoint subsets of $\R$, and witnesses
\[
 \bigl|\mathcal{P}^N(\R)\bigr|^W = \tau^+.
\]
\end{proposition}

\begin{proof}
Pairwise disjointness follows from $r_i \neq r_{i'}$ ($i \neq i'$). Forming $R_A = \bigcup_{j \in A} R_j \in \mathcal{P}^N(\R)$ for $A \in \mathcal{P}^V(\tau)$ injects $\mathcal{P}^V(\tau)$ into $\mathcal{P}^N(\R)$, giving $|\mathcal{P}^N(\R)|^W \ge \tau^+$, while $|\mathcal{P}^W(\R)|^W = (2^\tau)^W = \tau^+$ gives the matching upper bound.
\end{proof}

\section{Boolean supports and random evaluation operators}
\label{sy:analytic-section}

We work in $V$. For a set of columns $D$, write $E_D$ for conditional expectation onto those columns. We identify functions on a smaller product with their pullbacks to a larger one.

\begin{lemma}[Support reduction for invariant events]\label{sy:fixed-event}
If $D \subseteq I$ is countable in $V$ and $b \in \mathbb{A}$ is fixed by $\Fix(D)$, then $b \in \mathbb{A}_D$.
\end{lemma}

\begin{proof}
Choose a countable $U \supseteq D$ in $V$ supporting $b$. Because every color class has size $\omega_1^V$, we may pick for each $i \in U \setminus D$ a distinct coordinate $i' \notin U$ of the same color and let $\pi \in \Fix(D)$ transpose each pair $(i, i')$. Conditionally on $\Omega_D$, the events $b$ and $\pi b$ depend on disjoint sets of remaining coordinates and are therefore conditionally independent with equal conditional expectation $u = E_D \ind_b$. Since $\pi b = b$ in $\mathbb{A}$,
\[
 u = E_D(\ind_b \ind_{\pi b}) = (E_D \ind_b)(E_D \ind_{\pi b}) = u^2,
\]
whence $E_D((\ind_b - u)^2) = u - u^2 = 0$. Thus $\ind_b = u \in \{0,1\}$ almost everywhere, placing $b \in \mathbb{A}_D$.
\end{proof}

\begin{lemma}[Canonical bounded names]\label{sy:name-representation}
For every countable $D \subseteq I$ in $V$, each $y \in L^\infty(\Omega_D, m_D)$ determines a canonical real name $\dot{y} = \{(\check{q}, [y > q]) : q \in \Q,\; [y > q] \neq 0\}$ satisfying $\pi\dot{y} = \dot{(\pi y)}$ for all $\pi \in \mathcal{G}$ and $\ldb q < \dot{y} \rdb = [y > q]$. Conversely, every real name with a uniform ground-model bound and rational-cut values in $\mathbb{A}_D$ corresponds to a unique $y \in L^\infty(\Omega_D, m_D)$, and for $b \in \mathbb{A}_D$,
\begin{equation}\label{sy:local-equality}
 b \le \ldb \dot{y} = \dot{z} \rdb \quad \Longleftrightarrow \quad \ind_b y = \ind_b z \quad m_D\text{-a.e.}
\end{equation}
The same correspondence holds coordinatewise for uniformly bounded sequence names via the Banach lattice
\[
 X_D = \ell^\infty\bigl(\N, L^\infty(\Omega_D, m_D)\bigr), \qquad \|x\| = \sup_{n \in \N} \|x_n\|_\infty.
\]
\end{lemma}

\begin{proof}
Use lower Dedekind cuts for the reals. The Boolean events $[y>q]$ transform equivariantly under column permutations. Conversely, choose measurable representatives of the given cut values. The cut axioms and the bound involve only countably many conditions, so they hold simultaneously off a null set. Taking the supremum of the cut there and zero elsewhere gives $y$. Two values agree on $b$ exactly when all their rational cuts agree there, proving \eqref{sy:local-equality} and uniqueness. The cut description also gives the usual pointwise arithmetic and order. For sequences, use the canonical graph name with entries the names of the ordered pairs $(n,\dot y_n)$. All these names are hereditarily symmetric, and the construction commutes with permutations.
\end{proof}

Every $x\in X^W$ has such a representative at $G$. Take a name for a real code of $x$, use the zero sequence on invalid codes, and truncate each entry to $[-m,m]$ for an integer $m>\|x\|_\infty$. The countably many Boolean cut values have a common countable support in $V$. The same argument applies to scalars.

\begin{lemma}[Module evaluation operators]\label{sy:module-operators}
Suppose $\dot f\in\mathrm{HS}$ and $p\ne0$ forces, in the full extension, that $\dot f$ is a positive linear contraction on $\dot X$. Let $C\subseteq I$ be a countable ground-model support for both $\dot f$ and $p$. For each countable $D\supseteq C$ in $V$ there is a positive linear contraction $T_D:X_D\to L^\infty(\Omega_D)$ representing $\dot f(\dot x)$ below $p$ and zero below $\neg p$. These operators satisfy
\begin{align}
 T_D(hx) &= h T_D(x) && \bigl(h \in L^\infty(\Omega_D),\; x \in X_D\bigr), \label{sy:module-linearity}\\
 T_{D'}(x) &= T_D(x) && \bigl(C \subseteq D \subseteq D',\; x \in X_D\bigr), \label{sy:operator-compatibility}\\
 T_D(\pi x) &= \pi T_D(x) && \bigl(\pi \in \Fix(C),\; \pi[D] = D\bigr). \label{sy:operator-equivariance}
\end{align}
\end{lemma}

\begin{proof}
For $x \in X_D$ and $q \in \Q$, define the rational cuts of the output name by
\[
 b_q = \bigl(p \wedge \ldb \exists y\,((\dot{x}, y) \in \dot{f} \wedge q < y) \rdb\bigr) \;\vee\;
 \begin{cases}
  \neg p, & q < 0,\\
  0, & q \ge 0.
 \end{cases}
\]
Every member of $\Fix(D)$ fixes $p,\dot f,\dot x$ and hence $b_q$. Lemma~\ref{sy:fixed-event} gives $b_q\in\mathbb A_D$. The output is bounded by $\|x\|$, so Lemma~\ref{sy:name-representation} gives a unique $T_D(x)$. Positivity and the norm bound hold on both pieces. Apply forced linearity below $p$ to the scalar name $\dot h$ and the vector name $\dot x$ to get \eqref{sy:module-linearity}; both sides vanish off $p$. The same argument gives additivity. The cuts are independent of the ambient support, proving \eqref{sy:operator-compatibility}. Permuting the cuts by an element of $\Fix(C)$ preserving $D$ gives \eqref{sy:operator-equivariance}.
\end{proof}

\section{Recovering functionals by conditional expectation}
\label{sy:recovery-section}

\begin{lemma}[Bernoulli $F_2$-action with a fixed factor]\label{sy:relative-gap}
In $V$, let $H$ be a disjoint union of copies of $\Gamma = F_2 = \langle a, b \rangle$ acted on by left translation, inducing a column-permutation action on $\Omega_H = 2^{H \times \omega}$, and let $(Z_0, \nu)$ be a probability space with trivial $\Gamma$-action. Letting $E$ denote conditional expectation from $Z_0 \times \Omega_H$ onto $Z_0$ and $S_\Gamma = \{a, a^{-1}, b, b^{-1}\}$, we have
\begin{equation}\label{sy:relative-gap-equation}
 (8 - 4\sqrt{3})\|u - Eu\|_2^2 \;\le\; \sum_{g \in S_\Gamma} \|gu - u\|_2^2 \qquad \bigl(u \in L^2(Z_0 \times \Omega_H)\bigr),
\end{equation}
and every bounded positive $\Gamma$-invariant linear functional $\Phi$ on $L^\infty(Z_0 \times \Omega_H)$ satisfies
\begin{equation}\label{sy:state-factorization}
 \Phi = \Phi \circ E.
\end{equation}
\end{lemma}

\begin{proof}
A group element stabilizing a nonempty finite Walsh support in $H\times\omega$ has a positive power fixing a column. Freeness and torsion-freeness make the element trivial. Thus the nonconstant Walsh characters on $\Omega_H$ split into regular orbits. Tensoring with the fixed factor $L^2(Z_0)$ and applying the Cayley-tree estimate in Lemma~\ref{sp:spectral-gap} gives \eqref{sy:relative-gap-equation}, since each inverse contributes the same squared norm as its generator. If $\Phi(1)=0$, positivity gives $\Phi=0$. Otherwise normalize $\Phi$ to a state. The proof of Proposition~\ref{sp:state-factorization} uses only the probability measure, the measure-preserving action and the relative gap. Applied with $E$ as the fixed-factor expectation, it gives \eqref{sy:state-factorization}.
\end{proof}

In $V$, any countable set of columns containing $C$ can be enlarged to a countable $D=C\sqcup H$ such that $H\ne\varnothing$ and each color occurring in $H$ occurs there infinitely often. Identify each such color slice in $H$ with $F_2$ and act by left translation, fixing $I\setminus H$ pointwise. This embeds $F_2$ in $\Fix(C)$, since the movement sets are countable. Give $\N$ the probability measure $\rho(\{n\})=2^{-n-1}$. Then
\[
 X_D=L^\infty\bigl((\N\times\Omega_C)\times\Omega_H,\rho\otimes m_C\otimes m_H\bigr),
\]
and $E_C:X_D\to X_C$ integrates over $\Omega_H$ in each entry.

\begin{theorem}[Operator recovery from the core support]\label{sy:recovery}
Let $(T_D)$ be the evaluation operators of Lemma~\ref{sy:module-operators} with core support $C$, and let $D = C \sqcup H$ be enlarged as above. For every $x \in X_D$ and $h \in L^\infty(\Omega_D)$,
\begin{equation}\label{sy:recovery-equation}
 \int_{\Omega_D} h T_D(x)\,dm_D = \int_{\Omega_C} T_C\bigl(E_C(hx)\bigr)\,dm_C.
\end{equation}
Consequently, at most one positive contraction $f\in(X^*)^N$ can give rise to a specified pair $(C,T_C)$ through a name $\dot f\in\mathrm{HS}$ and a condition $p\in G$ as in Lemma~\ref{sy:module-operators}.
\end{theorem}

\begin{proof}
Define a positive bounded functional $\Phi$ on $X_D$ by $\Phi(y) = \int_{\Omega_D} T_D(y)\,dm_D$. By \eqref{sy:operator-equivariance} and measure invariance, $\Phi$ is invariant under the constructed $F_2$-action in $\Fix(C)$ on $H$, so Lemma~\ref{sy:relative-gap} (with $Z_0 = \N \times \Omega_C$) yields $\Phi = \Phi \circ E_C$. Applying this to $y = hx$ and using \eqref{sy:module-linearity}--\eqref{sy:operator-compatibility} gives
\[
 \int_{\Omega_D} h T_D(x)\,dm_D = \Phi(hx) = \Phi(E_C(hx)) = \int_{\Omega_C} T_C(E_C(hx))\,dm_C,
\]
as claimed. If $y,y'$ are two possible values of $T_D(x)$ for the same pair $(C,T_C)$, taking $h=\sgn(y-y')$ gives $\int|y-y'|\,dm_D=0$. For two realizations with conditions $p,p'\in G$, represent any $x\in X^W$ on a common enlargement $D$ as above. The two output names agree below $p\wedge p'\in G$, so the realized functionals agree at $x$.
\end{proof}

\begin{theorem}[External size of the symmetric-model dual]\label{sy:dual-count}
In the colored symmetric model $N$,
\[
 \bigl|(X^*)^N\bigr|^W = \tau.
\]
\end{theorem}

\begin{proof}
For countable $C$, measurable functions on $\Omega_C$ modulo null sets are coded by countably many Borel sets. Thus in $V$ both $L^\infty(\Omega_C)$ and $X_C$ have size at most $\mathfrak c^V$. There are at most
\[
 (\mathfrak c^V)^{\mathfrak c^V}=2^{\aleph_1^V}=\tau
\]
maps between them per support, and only $\tau$ supports. The candidate pairs $(C,T_C)$ therefore form a ground-model set of size at most $\tau$.

Let $f\in(X^*)^N$ be a positive contraction. Since $N$ and $W$ agree on $X$, its operations and the reals, $f$ is a positive contraction in $W$. Choose a hereditarily symmetric name for $f$. The ordinary truth lemma gives a condition $p\in G$ forcing this property, and the name and condition have a common countable support. Thus $f$ has a code. In $W$ the coding relation is definable from $G$ since the ground model is $L^W$ and the construction of the operators takes place there. Taking the $<_L$-least code gives an injection by Theorem~\ref{sy:recovery}.

By Lemma~\ref{sp:Jordan} in $N$, every bounded functional is the difference of two positive ones. Dividing each part by a positive integer bounding its norm reduces the count to positive contractions, giving the upper bound $\tau$. The maps $x\mapsto r x_0$ for $r\in\R^W$ give the lower bound.
\end{proof}

\section{An equivariant Banach limit and Freiling's principle}
\label{sy:section-lifting}\label{sy:section-freiling}

To obtain a Banach limit in $N$, we construct the operators on all countable supports simultaneously in $V$. Compatibility and equivariance then give a single symmetric graph name.

\begin{theorem}[Equivariant lifting of Banach limits]\label{sy:lift}
Every ground-model Banach limit $\lambda_0$ on $\ell^\infty(\N)^V$ extends to a Banach limit $\widehat{\lambda}_0:X^W\to\R^W$ whose graph belongs to $N$. In particular, $N\models\BL$.
\end{theorem}

\begin{proof}
Work in $V$, where Banach limits exist by Hahn--Banach: extend the constant-value functional on constant sequences under the sublinear bound $x\mapsto\limsup_{m\to\infty}m^{-1}\sum_{n<m}x_n$. Applying the bound to $-x$ for $x\ge0$ gives positivity, and applying it to $\pm(x-\sigma x)$ gives shift invariance. Fix any ground-model Banach limit $\lambda_0$. For each countable $D \subseteq I$ in $V$ and $x = (x_n)_{n \in \N} \in X_D$, the linear functional $h \mapsto \lambda_0\bigl((\int_{\Omega_D} h x_n\,dm_D)_{n \in \N}\bigr)$ on $L^1(\Omega_D, m_D)$ is bounded in norm by $\|x\|$, so $(L^1(\Omega_D))^* = L^\infty(\Omega_D)$ in $V$ supplies a unique $L_D(x) \in L^\infty(\Omega_D)$ with $\|L_D(x)\|_\infty \le \|x\|$ satisfying
\begin{equation}\label{sy:lifting-identity}
 \int_{\Omega_D} h L_D(x)\,dm_D = \lambda_0\left(\left(\int_{\Omega_D} h x_n\,dm_D\right)_{n \in \N}\right) \qquad \bigl(h \in L^1(\Omega_D)\bigr).
\end{equation}
Testing \eqref{sy:lifting-identity} against nonnegative $h$ proves positivity. Uniqueness gives linearity, $L_D(\ind)=1$ and $L_D(\sigma x)=L_D(x)$. On sequences of constant random variables the output is the constant $\lambda_0(x)$. Testing against $hu$ for $u\in L^\infty(\Omega_D)$ gives $L_D(ux)=uL_D(x)$. For $D\subseteq D'$ and $x\in X_D$, replacing a test function on $\Omega_{D'}$ by $E_Dh$ proves $L_{D'}(x)=L_D(x)$. A change of variables gives
\begin{equation}\label{sy:lifting-equivariance}
 L_{\pi[D]}(\pi x) = \pi L_D(x) \qquad (\pi \in \mathcal{G}).
\end{equation}

Write $\langle\dot x,\dot y\rangle^\bullet$ for the canonical name of an ordered pair and $\widehat{L_D(x)}$ for the cut name of $L_D(x)$. In $V$ form
\[
 \dot{\mathcal L}=\bigl\{(\langle\dot x,\widehat{L_D(x)}\rangle^\bullet,1_{\mathbb A}):
  D\in[I]^{\le\omega},\ x\in X_D\bigr\}.
\]
By \eqref{sy:lifting-equivariance}, each permutation sends the displayed pairs to pairs in the same name. All subnames are hereditarily symmetric, so $\dot{\mathcal L}^G\in N$. Every vector has a representative, and compatibility lets us compare any two representatives on a common support $D$. If $b=\ldb\dot x=\dot y\rdb\in G$, then $b\in\mathbb A_D$ and
\[
 \ind_b\bigl(L_D(x)-L_D(y)\bigr)=L_D\bigl(\ind_b(x-y)\bigr)=0
\]
by \eqref{sy:local-equality}. Hence the graph is single-valued. Representing vectors and scalars on a common support gives additivity and real linearity by the module identity. If $\dot x^G\ge0$, its coordinatewise positive part is another representative, proving positivity. Normalization and shift invariance pass to the interpretation, so it agrees with ordinary limits by Definition~\ref{intro:BL} and the observation following it. The constant representatives show that it extends $\lambda_0$.
\end{proof}

\begin{theorem}\label{sy:freiling}
The symmetric model $N$ satisfies Freiling's principle $\mathsf{F}$, as does every transitive submodel $M \subseteq N$ of $\B$ sharing all reals and real sequences with $N$.
\end{theorem}

\begin{proof}
The three models $M,N,W$ agree on the relevant real codes. Ill-foundedness of a countable tree is witnessed by a real branch, Borel membership by a truth assignment on the well-founded code tree, and nullness by rational open covers of arbitrarily small total length. The covering relation is absolute since the models have the same reals. Thus the premise for a given function transfers upwards from $M$ to $N$ and from $N$ to $W$, and a witnessing sequence transfers downwards.

Fix such a function $F\in N$ and a name $\dot F\in\mathrm{HS}$. Choose $p\in G$ forcing the premise in the full extension, and a common countable support $C$ of $p$ and $\dot F$. In $V$ choose distinct columns $i_n$ of one color outside $C$. Let $\dot s_n$ name the uniform random variable $\sum_{k\ge0}2^{-k-1}\dot r_{i_n}(k)$ and let $\dot s$ name their sequence.

Fix $n$. By the maximum principle in $V$, choose a real name $\dot c$ which $p$ forces to code a null $G_\delta$ cover of $\dot F(d_n(\dot s))$. We may use lists of rational intervals of total length at most $2^{-k}$ for the $k$th open set. Use the empty cover off $p$ and replace the resulting code by a canonical name with countable support $U$. Choose $j$ of the color of $i_n$ outside $C\cup U\cup\{i_m:m\in\N\}$. The transposition $\pi=(i_n\ j)$ fixes $p$ and $\dot F$ and leaves the sequence of undeleted columns fixed. Hence $p$ forces the same covering property for $\pi\dot c$, whose support $\pi[U]$ omits $i_n$.

The condition $p$ and the new code depend only on columns other than $i_n$. For almost every choice of those columns in $p$, the coded open sets have the stated length bounds. Integrating first over $i_n$, the probability that $\dot s_n$ lies in their intersection is zero. Fubini's theorem gives $p\Vdash\dot s_n\notin\dot F(d_n(\dot s))$. The same $p$ works for every $n$, so $\dot s^G$ is the required sequence.
\end{proof}

\section{The symmetric hereditary cut and full Collection}
\label{sy:cut-section}

Define the hereditary-size cut of the colored symmetric model by
\begin{equation}\label{sy:cut-definition}
 M = H_{\tau^+}^W \cap N = \{x \in N : |\tc(\{x\})|^W \le \tau\}.
\end{equation}
To verify Collection, we first bound the ranks of names for members of $M$. We can then cover a family of witness names by a small ground-model set and close that set under the group action.

\Needspace{6\baselineskip}
\begin{lemma}[Ground-model covering and low-rank names]\label{sy:covering}\label{sy:low-names}
\leavevmode
\begin{enumerate}
 \item For any $A \in V$, infinite cardinal $\lambda$ of $V$, and $B \subseteq A$ in $W$ with $|B|^W \le \lambda$, there exists $A_0 \in V$ such that $B \subseteq A_0 \subseteq A$ and $|A_0|^V \le \lambda$.
 \item Every $x \in N$ of set-theoretic rank $\alpha$ in $W$ admits a name $\sigma^\flat \in \mathrm{HS}$ of syntactic name-rank $\operatorname{rk}_{\mathrm{nm}}(\sigma^\flat) \le \alpha$.
 \item The cut $M$ belongs to $N$ as an element.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Take $A_0=\varnothing$ if $B=\varnothing$. Otherwise, choose a name for a surjection from $\lambda$ onto $B$ and a condition $p\in G$ forcing these properties and $B\subseteq\check A$ for the chosen name of $B$. For each $\xi<\lambda$ the nonzero Boolean values below $p$ for distinct possible images in $A$ are disjoint. The ccc leaves at most countably many images at each $\xi$. Their union over $\xi<\lambda$ is a suitable $A_0\in V$.

(ii) By transfinite induction on $\alpha = \operatorname{rk}(x)$, given $\sigma \in \mathrm{HS}$ with $\sigma^G = x$, form in $V$
\[
 \sigma^\flat = \{(\rho, p) : \rho \in \mathrm{HS},\; \operatorname{rk}_{\mathrm{nm}}(\rho) < \alpha,\; p \Vdash \rho \in \sigma\}.
\]
The names of rank less than $\alpha$ form a set in $V$ by recursion on the name hierarchy. Every permutation fixing $\sigma$ fixes $\sigma^\flat$, which therefore lies in $\mathrm{HS}$ and has name-rank at most $\alpha$. Its interpretation is contained in $x$. Conversely, each $y\in x$ has a hereditarily symmetric name $\rho$ of rank less than $\alpha$ by induction. The truth lemma gives $p\in G$ forcing $\rho\in\sigma$, so $y\in(\sigma^\flat)^G$.

(iii) Regularity of $\tau^+$ in $W$ bounds the rank of every $x\in M$ strictly below $\tau^+$. By (ii) each such $x$ has a name in the ground-model set
\[
 T=\{\sigma\in\mathrm{HS}:\operatorname{rk}_{\mathrm{nm}}(\sigma)<\tau^+\}.
\]
The name $\dot M=\{(\sigma,p):\sigma\in T,\ p\Vdash|\tc(\{\sigma\})|\le\check\tau\}$ is fixed by $\mathcal G$ and has hereditarily symmetric subnames. By the truth lemma its value is exactly $M$.
\end{proof}

\begin{proposition}\label{sy:collection}\label{sy:omega-closure}\label{sy:cut-base}
The symmetric model $N$ satisfies $({}^\omega N)^W \subseteq N$ and $N \models \mathsf{DC}$, and the cut $M = H_{\tau^+}^W \cap N$ satisfies $\B$ while sharing $\R$, $\R^\omega$, and $X = \ell^\infty(\N)$ with $N$ and $W$.
\end{proposition}

\begin{proof}
Let $(x_n)_{n<\omega}$ be a sequence in $W$ with terms in $N$. By Lemma~\ref{sy:low-names}(ii) we can choose in $W$ names for the $x_n$ from the ground-model set of hereditarily symmetric names of rank below $\sup_n(\operatorname{rk}(x_n)+1)$. Part (i) of that lemma covers these names by a countable ground-model set, enumerated in $V$ as $(\rho_m)_{m<\omega}$ with repetitions allowed. In $V$ the union of countable supports for these names is countable and supports the canonical sequence name. Hence $(\rho_m^G)_{m<\omega}\in N$. The function $k(n)=\min\{m:\rho_m^G=x_n\}$ belongs to $W$ and is coded by a real, so $k\in N$. Composition recovers the original sequence in $N$.

If all $x_n$ belong to $M$, the sequence itself has hereditary size at most $\tau$ in $W$, so it lies in $M$. For a serial relation on a nonempty set in either model, a chain constructed in $W$ therefore belongs to that model. This proves $\mathsf{DC}$ in both. The cut is transitive and closed under pairing and union by the hereditary size bound. It contains $\omega$ and $\mathcal P^N(\omega)$ since $\mathfrak c^W=\tau$. Extensionality and Foundation follow from transitivity. The same size bound gives the common real and sequence spaces, including the operations and norm of $X$.

For Separation, relativize the formula to the set $M\in N$ and separate in $N$. Any resulting subset of a member of $M$ has hereditary size at most $\tau$ in $W$. For Collection, suppose $M\models\forall x\in a\,\exists y\,\varphi(x,y,\vec u)$ with $a,\vec u\in M$. In $W$ choose witnesses $y_x\in M$ and names $\sigma_x\in T$ for them, with $T$ as in Lemma~\ref{sy:covering}(iii). Since $|a|^W\le\tau$, part (i) gives a ground-model cover $T_0\subseteq T$ of the chosen names with $|T_0|^V\le\tau$. In $V$ put
\[
 T_1 = \{\pi\sigma : \sigma \in T_0,\; \pi \in \mathcal{G}\}.
\]
By Lemma~\ref{sy:group-size-and-reals}, $|T_1|^V\le\tau$. The name $\{(\rho,1_{\mathbb A}):\rho\in T_1\}$ is hereditarily symmetric because $T_1$ is invariant. Its value $b_0\in N$ has size at most $\tau$ in $W$. In $N$ form $b=b_0\cap M$ by Separation. It contains every chosen witness. In $W$ its transitive closure is covered by at most $\tau$ sets of size at most $\tau$, so $b\in M$. This proves full Collection.
\end{proof}

\begin{theorem}\label{sy:cut-theorem}\label{sy:CE}
The colored symmetric cut $M = H_{\tau^+}^W \cap N$ satisfies
\[
 M \models \B + \mathsf{F} + \BL + \CE + \Dual(\ell^\infty(\N)) + \neg\Pow(\R),
\]
with $(X^*)^M = (X^*)^N$. Consequently, the consistency of $\mathsf{ZFC}$ implies the consistency of this theory.
\end{theorem}

\begin{proof}
By Proposition~\ref{sy:cut-base}, $M$ satisfies $\B$ and has the same reals and real sequences as $N$. Theorem~\ref{sy:freiling} gives $\mathsf{F}$ in $M$. Bounded linearity is absolute between the two models because $X$, its operations and $\R$ agree. Every graph in $(X^*)^N$ is a subset of $X\times\R$ and has hereditary size at most $\tau$ in $W$. By Theorem~\ref{sy:dual-count}, $W$ computes the cardinality of $(X^*)^N$ as $\tau$. Hence the entire set $(X^*)^N$ belongs to $M$ and is its full dual. In particular, the Banach limit of Theorem~\ref{sy:lift} belongs to $M$.

Every individual subset of $\R$ in $N$ belongs to $M$ by the same hereditary size bound. A power set of $\R$ in $M$ would thus equal $\mathcal P^N(\R)$, whose external size is $\tau^+$ by Proposition~\ref{sy:real-subsets}. This is impossible.

Finally, for $A\in M$, countable closure gives $(A^\omega)^N=(A^\omega)^W$. In $W$ this set has size at most $\tau^{\aleph_0}=\tau$ since $\tau=\mathfrak c^W$. Its hereditary size is at most $\tau$ as well, since the graphs use only pairs from $\omega\times A$. It therefore belongs to $M$ and supplies its full countable power of $A$. The relative consistency assertion follows by the Boolean-valued argument of Corollary~\ref{md:relative-consistency}.
\end{proof}

\Needspace{16\baselineskip}
\part{The Third Dual and the Real Power Set}
\label{part:duality}

In both cuts the dual of $\ell^\infty(\N)$ has hereditary size at most the continuum of the forcing extension. This gives the third dual of $c_0(\N)$. To see why the fourth dual fails, we give the argument of \cite[Lemma~6.9 and Theorems~6.10 and~6.12]{Sun} inside $\B$, making explicit the sets used at each step. A family of almost disjoint sets indexed by the branches of the binary tree gives a contractive projection onto a copy of $\ell^1(2^\N)$ in the third dual. Each subset of the branch space then determines an individual functional on the third dual. Collecting all these functionals would collect all subsets of the branch space.

\section{The third and fourth full duals of \texorpdfstring{$c_0(\N)$}{c0(N)} over \texorpdfstring{$\B$}{B}}
\label{fd:section}

Throughout this section we work internally in $\B$ and write
\[
 X = \ell^\infty(\N), \qquad X_0 = c_0(\N), \qquad K = 2^\N.
\]
For $E$ a normed space, we write $E^*$ only when $\Dual(E)$ has been established; statements concerning individual bounded linear functionals require no set of all functionals.

\Needspace{5\baselineskip}
\begin{lemma}\label{fd:sequence-sets}\label{fd:first-two}
In $\B$, the sets $\R^\N$ and $K^\N$ exist, and $c_0(\N)$, $\ell^1(\N)$, $\ell^\infty(\N)$, $\ell^1(K)$, and $\ell^1(\R)$ exist as Banach spaces \textup{(}without assuming $\Pow(K)$ or $\Pow(\R)$\textup{)}. Moreover, the first two full continuous duals of $c_0(\N)$ exist in $\B$ and satisfy $c_0(\N)^* \cong \ell^1(\N)$ and $\ell^1(\N)^* \cong \ell^\infty(\N)$ isometrically, and any existing full dual $E^*$ is a Banach space under the operator norm.
\end{lemma}

\begin{proof}
A fixed pairing of natural numbers codes a sequence of subsets of $\N$ by one subset of $\N$. Using rational cuts, Separation and Replacement therefore give $\R^\N$ and $K^\N$. Separation gives $c_0(\N)$, $\ell^1(\N)$ and $X$. Coordinatewise limits of Cauchy sequences in the supremum norm converge uniformly, and uniform limits preserve convergence to zero.

For $S=K$ or $\R$, write $\|a\|_1$ for the supremum of the finite sums of $|a(t)|$ when these sums are bounded. The finite subsets of $S$ form a set by taking ranges of finite tuples. For $(r,b)\in S^\N\times\ell^1(\N)$ define
\[
 a_{r,b}(t)=\sum_{\{n:r(n)=t\}}b(n),\qquad t\in S.
\]
Absolute convergence gives $\|a_{r,b}\|_1\le\|b\|_1$. Conversely, for any $a:S\to\R$ with bounded finite sums of absolute values, each level
$F_j=\{t:|a(t)|\ge 1/(j+1)\}$ is finite. List the new points of each level in lexicographic order on $K$ or the usual order on $\R$. This enumerates the support without repetitions. Use their values as coefficients and, for a finite support, pad with a fixed point of $S$ and zero coefficients. The resulting pair satisfies $a=a_{r,b}$. Replacement on the set of pairs thus forms all of $\ell^1(S)$.

For a Cauchy sequence in any of these $\ell^1$ spaces, Replacement forms its coordinatewise limit. Passing a Cauchy bound to the limit on each finite set of coordinates and then taking the supremum gives summability and norm convergence. The vector operations and norms in all five spaces are graphs obtained by Replacement.

For a bounded functional on $c_0(\N)$, testing against finite sign vectors shows that its values on $e_n$ form an $\ell^1$ sequence of norm at most the functional norm. For a bounded functional on $\ell^1(\N)$, the unit vectors give a bounded sequence with the same norm bound. In both cases density of the finitely supported sequences gives the pairing $x\mapsto\sum_n a_nx_n$. Conversely, each such pairing has norm at most the norm of its coefficient sequence. This proves both isometries. Replacement first forms each graph and then collects these graphs over the corresponding coefficient space.

Finally, for any existing dual $E^*$, the supremum of absolute values on the unit ball gives the norm by Replacement and real completeness. A norm-Cauchy sequence of functionals has a pointwise limit graph by Replacement. Passing the Cauchy bound to the limit on the unit ball proves boundedness and norm convergence, and linearity passes to pointwise limits.
\end{proof}

We next recall the $\ell^1$-direct-sum atomic--singular decomposition on $\ell^\infty(\N)$ \cite[Proposition~6.3]{Sun}.

\begin{proposition}\label{fd:atomic}
In $\B$, every bounded linear functional $\varphi : X \to \R$ admits a unique decomposition
\[
 \varphi=\varphi_a+\psi,\qquad
 \varphi_a(x)=\sum_{n\in\N}a_nx_n,\qquad \psi|_{X_0}=0,
\]
where $a=(\varphi(e_n))_{n\in\N}\in\ell^1(\N)$ and $\|\varphi\|=\|a\|_1+\|\psi\|$. Whenever $D=X^*$ exists, $\Pi_{\mathrm{s}}(\varphi)=\psi$ defines a contractive linear projection onto $D_{\mathrm{s}}=\{\psi\in D:\psi|_{X_0}=0\}$.
\end{proposition}

\begin{proof}
Finite sign tests show $\sum_{n \in F} |\varphi(e_n)| \le \|\varphi\|$, so $a \in \ell^1(\N)$ and $\psi = \varphi - \varphi_a$ vanishes on finitely supported sequences and hence on $X_0$; evaluation on $e_n$ gives uniqueness. Given $\varepsilon > 0$, choose $x$ in the unit ball of $X$ with $\psi(x) > \|\psi\| - \varepsilon$, and replace its first $m$ entries by $\sgn(a_n)$ ($n < m$) to obtain $y^{(m)}$ in the unit ball with $y^{(m)} - x$ finitely supported. Then $\psi(y^{(m)}) = \psi(x)$ and
\[
 \|\varphi\| \ge \varphi(y^{(m)}) \ge \sum_{n < m} |a_n| - \sum_{n \ge m} |a_n| + \|\psi\| - \varepsilon;
\]
letting $m\to\infty$ and then $\varepsilon\downarrow0$ gives $\|\varphi\|\ge\|a\|_1+\|\psi\|$. The reverse inequality is the triangle inequality. When $D$ exists, Separation and Replacement form $D_{\mathrm{s}}$ and $\Pi_{\mathrm{s}}$. The formula for $a$ gives linearity, and $\Pi_{\mathrm{s}}$ fixes $D_{\mathrm{s}}$ pointwise.
\end{proof}

\begin{lemma}[Tree-indexed Banach limits]\label{fd:branches}
In $\B + \BL$, given a Banach limit $L_0$, there exists a set-indexed family $(A_r, \mu_r)_{r \in K}$ such that each $A_r \subseteq \N$, $A_r \cap A_s$ is finite for $r \neq s$, each $\mu_r : X \to \R$ is a Banach limit, and $\mu_r(\ind_{A_s}) = \delta_{rs}$ \textup{(}so $\|\mu_r - \mu_s\| = 2$ for $r \neq s$\textup{)}.
\end{lemma}

\begin{proof}
Partition $\N$ consecutively into pairwise disjoint blocks $B_t$ of length $2^{|t|}$ as $t$ ranges over $2^{<\N}$ ordered by length and lexicographically. For each branch $r \in K = 2^\N$, set
\[
 A_r = \bigcup_{n \in \N} B_{r \upharpoonright n}, \qquad (T_r x)_n = 2^{-n} \sum_{k \in B_{r \upharpoonright n}} x_k, \qquad \mu_r = L_0 \circ T_r.
\]
Each $T_r$ is a positive unital contraction. Cancellation of all but the two endpoints of a shifted block gives
\[
 |(T_r\sigma x-T_rx)_n|\le 2^{1-n}\|x\|_\infty.
\]
Since $L_0$ vanishes on $X_0$, the functional $\mu_r$ is shift-invariant and hence a Banach limit. Distinct branches share only finitely many prefixes, so $A_r\cap A_s$ is finite for $r\ne s$. The sequence $T_r\ind_{A_s}$ is identically one if $r=s$ and eventually zero otherwise. Thus $\mu_r(\ind_{A_s})=\delta_{rs}$. Testing $\mu_r-\mu_s$ on $2\ind_{A_r}-\ind$ gives the lower bound $2$ for distinct branches, and the triangle inequality gives equality. Replacement over $X$ and then $K$ forms the family.
\end{proof}

\begin{theorem}\label{fd:complemented}\label{fd:power-detection}
Over $\B$, assume $\BL$ and $\Dual(X)$, and set $D = X^*$.
\begin{enumerate}
 \item There exist linear contractions $E : \ell^1(K) \to D$ and $R : D \to \ell^1(K)$ satisfying $R \circ E = \mathrm{id}_{\ell^1(K)}$ and $E(e_r) = \mu_r$ for all $r \in K$; in particular, $D$ contains a $1$-complemented isometric copy of $\ell^1(K)$.
 \item If in addition $\Dual(D)$ holds, then $\Pow(\R)$ holds. That is, $\B$ proves
 \[
  \BL + \Dual(X) + \Dual(X^*) \;\Longrightarrow\; \Pow(\R).
 \]
\end{enumerate}
\end{theorem}

\begin{proof}
(i) For the family of Lemma~\ref{fd:branches}, put
\[
 E(a)(x)=\sum_{r\in K}a(r)\mu_r(x).
\]
The sum converges absolutely on the enumerated support of $a$ and is independent of its ordering. It defines a bounded linear functional vanishing on $X_0$, with $\|E(a)\|\le\|a\|_1$ and $E(a)(\ind_{A_r})=a(r)$. Replacement over $X$ and $\ell^1(K)$ gives a linear contraction $E$ with range in $D_{\mathrm{s}}$.

For $\psi\in D_{\mathrm{s}}$ and a finite $F\subseteq K$, put $C_r=A_r\setminus\bigcup_{s\in F\setminus\{r\}}A_s$ for $r\in F$. These sets are pairwise disjoint, and $A_r\setminus C_r$ is finite. Since $\psi$ vanishes on $X_0$,
\[
 \sum_{r \in F} |\psi(\ind_{A_r})| = \psi\left(\sum_{r \in F} \sgn(\psi(\ind_{A_r})) \ind_{C_r}\right) \le \|\psi\|.
\]
Thus $P\psi=(\psi(\ind_{A_r}))_{r\in K}$ defines a contraction $P:D_{\mathrm{s}}\to\ell^1(K)$. By Proposition~\ref{fd:atomic}, $R=P\circ\Pi_{\mathrm{s}}$ is a contraction on $D$ with values in $\ell^1(K)$. Since $R E=P E=\mathrm{id}$, we have $\|a\|_1\le\|E(a)\|\le\|a\|_1$, and $E R$ is a norm-one projection onto the range of $E$.

(ii) Suppose $D^*$ exists. For each individually given subset $A\subseteq K$, Replacement on $\ell^1(K)$ gives the functional $f_A(a)=\sum_{r\in A}a(r)$ of norm at most one. Thus $F_A=f_A\circ R$ belongs to $D^*$ and satisfies $F_A(\mu_r)=\ind_A(r)$ for every $r$. By Separation form
\[
 \mathcal T=\{F\in D^*:\|F\|\le1,\ \forall r\in K\;\ F(\mu_r)\in\{0,1\}\}.
\]
Replacement sends $F\in\mathcal T$ to $\{r\in K:F(\mu_r)=1\}$. Its image contains every subset $A$ by the calculation for $F_A$, proving $\Pow(K)$. Fix the rational-cut injection $j:\R\to K$. Replacement on $\mathcal P(K)$ now gives all inverse images $j^{-1}[B]$, which exhaust the subsets of $\R$ since $j^{-1}[j[A]]=A$ for every $A\subseteq\R$.
\end{proof}

\begin{corollary}\label{fd:exact-stop}
In every model of $\B + \BL + \Dual(\ell^\infty(\N)) + \neg\Pow(\R)$, the first three full continuous duals of $c_0(\N)$ exist as Banach spaces, whereas the fourth full continuous dual does not exist.
\end{corollary}

\begin{proof}
Precomposition with a surjective linear isometry transports bounded functionals isometrically in both directions, and Replacement transports any set collecting them. By Lemma~\ref{fd:first-two}, the second dual is isometric to $X$, so the third is isometric to $D=X^*$. A fourth dual would therefore supply $D^*$, contrary to Theorem~\ref{fd:power-detection}(ii).
\end{proof}

\section{Consequences and independence of the real power set}
\label{end:section}

\begin{proof}[Proof of Theorem~\ref{intro:main}]
Theorem~\ref{md:countermodel}, Corollary~\ref{md:relative-consistency} and Proposition~\ref{md:CE} give the first construction. Theorem~\ref{sy:cut-theorem} gives the second. In each case Corollary~\ref{fd:exact-stop} determines the length of the dual tower.
\end{proof}

\begin{corollary}\label{end:negative-answer}
Assuming $\Con(\mathsf{ZFC})$, the theory $\B + \mathsf{F} + \CE + \BL + \Dual(\ell^\infty(\N))$ does not prove $\Pow(\R)$ \textup{(}answering \cite[Question~14.9]{Sun} negatively\textup{)}. The same nonimplication holds upon omitting $\mathsf{F}$ or $\CE$ or both. In particular, the equivalence $\Iter_3(c_0(\N))\leftrightarrow\neg\BL$ is unprovable even over $\B+\mathsf F+\CE+\neg\Pow(\R)$.
\end{corollary}

The ambient symmetric model and its cut agree on the reals and on the full dual of $\ell^\infty(\N)$. The collection of all sets of reals distinguishes them.

\begin{theorem}\label{end:independence}
Let $T = \B + \mathsf{F} + \BL + \Dual(\ell^\infty(\N))$. Then $\Con(\mathsf{ZFC})$ implies both $\Con(T + \CE + \Pow(\R))$ and $\Con(T + \CE + \neg\Pow(\R))$.
\end{theorem}

\begin{proof}
In Part~\ref{part:symmetric}, $N \models \mathsf{ZF} + \mathsf{DC} + \BL + \mathsf{F}$ (Theorems~\ref{sy:lift} and~\ref{sy:freiling}, Proposition~\ref{sy:omega-closure}), and $\mathsf{ZF}$ supplies $\Dual(\ell^\infty(\N))$, $\CE$, and $\Pow(\R)$, giving $N \models T + \CE + \Pow(\R)$. Its cut $M$ satisfies $T + \CE + \neg\Pow(\R)$ by Theorem~\ref{sy:cut-theorem}.
\end{proof}

\begin{proposition}\label{end:global-profile}
Both hereditary cuts constructed in Parts~\ref{part:hod} and~\ref{part:symmetric} satisfy $\CE + \BCE + \neg\BD$, with the third dual $D = (\ell^\infty(\N))^*$ of $c_0(\N)$ witnessing the failure of $\BD$.
\end{proposition}

\begin{proof}
Proposition~\ref{md:CE} and Theorem~\ref{sy:CE} give $\CE$ in the two cuts, hence $\BCE$ by restriction to Banach spaces. In each cut $D$ is a Banach space by Lemma~\ref{fd:first-two}, and Corollary~\ref{fd:exact-stop} rules out its full dual.
\end{proof}

\Needspace{13\baselineskip}
\part{Uniform Hereditary Supports}
\label{part:hilbert}

We now construct the model of $\B+\BD+\neg\BCE$ in Theorem~\ref{main:separation}. In Parts~\ref{part:hilbert} and~\ref{part:duals}, $V\subseteq V'\subseteq W$ are models of $\mathsf{ZFC}$, and $M$ is a transitive set in $W$. We use Kuratowski ordered pairs, identify functions with their graphs, and write $q\le p$ when $q$ is stronger than $p$. An automorphism fixes a name if its recursive action leaves the name literally equal to itself. Closure and distributivity at $\kappa$ concern sequences of length strictly less than $\kappa$.

\section{The external forcing construction}
\label{mod:forcing-section}\label{mod:sec-universe}

Apply Laver's preparation theorem~\cite{Laver1978} to obtain a ground model $V$ in which $\delta$ is supercompact and remains so after any ${<}\delta$-directed closed forcing. In $V$ fix
\begin{equation}\label{mod:old-parameters}
 \mu = \delta^+, \qquad \lambda = 2^\delta, \qquad \nu = \lambda^+, \qquad H = \ell^2(\omega_1; \R).
\end{equation}
The symbols $\mu,\lambda,\nu$ denote these ground-model ordinals throughout. In particular, $\lambda=(2^\delta)^V$. We call objects in $V$ \emph{old}. Since $\delta$ is strongly inaccessible in $V$, the sets $H$, $\mathcal P(H)$, and $O(H)$ belong to $V_\delta^V$ and each has cardinality less than $\delta$. Also $\mu\le\lambda$ and $\lambda^\delta=\lambda$ in $V$.

We define the forcing that will add labels to the vectors of $H$ now, in $V$, and use it only at the last stage. Put
\begin{equation}\label{mod:old-forcing}
 \mathbb{P} = \bigl\{p : H \times \mu \times \mu \rightharpoonup 2 \;\big|\; |\dom(p)| \le \delta\bigr\}^V, \qquad q \le p \;\Longleftrightarrow\; q \supseteq p,
\end{equation}
with top element $1=\varnothing$. In $V$ the union of a descending sequence of length less than $\mu$ is a condition, since the union of at most $\delta$ sets of size at most $\delta$ has size at most $\delta$. Thus $\mathbb P$ is ${<}\mu$-closed in $V$. Moreover,
\begin{equation}\label{mod:forcing-size}
 |\mathbb{P}|^V = \lambda.
\end{equation}
The coordinate set has size $\mu$, so $\mu^\delta\le(2^\delta)^\delta=\lambda$ bounds the number of conditions. Arbitrary bit assignments on a fixed set of $\delta$ coordinates give the reverse bound.

First pass to $V'=V[K]$ by a two-step iteration $\mathbb Q$.
\begin{enumerate}
 \item Force with $\Add(\delta,\nu)$, using partial functions from $\nu\times\delta$ to $2$ of size less than $\delta$. Unions witness ${<}\delta$-directed closure. The generalized $\Delta$-system argument and $\delta^{<\delta}=\delta$ give the $\mu$-chain condition. Thus this forcing preserves cardinals and, by preparation, the supercompactness of $\delta$. It adds at least $\nu$ distinct subsets of $\delta$.
 \item In the resulting extension take a normal measure on $\delta$ and use Prikry forcing~\cite[Theorem~9.10]{KaragilaNotes}. Conditions with the same finite stem are compatible, so this forcing has the $\mu$-chain condition. It preserves cardinals, adds no bounded subsets of $\delta$, and changes $\cf(\delta)$ to $\omega$.
\end{enumerate}
The iteration $\mathbb Q$ therefore has the $\mu$-chain condition in $V$ and preserves the cardinals in~\eqref{mod:old-parameters}. Finally, force over $V'$ with the old partial order $\mathbb P$ of~\eqref{mod:old-forcing}, obtaining
\[
 W = V'[G].
\]

\begin{proposition}\label{mod:external-universe}
The extensions $V\subseteq V'\subseteq W$ have the following properties.
\begin{enumerate}
 \item In $V'$ the old partial order $\mathbb P$ is ${<}\mu$-distributive. It adds no sequence of length less than $\mu$ of elements of any fixed set in $V'$.
 \item In $W$, $\delta$ is a strong-limit cardinal of cofinality $\omega$, $\mu$ is a regular cardinal, $\nu$ remains a cardinal, and
 \begin{equation}\label{mod:arithmetic}
  \delta^{\aleph_0} = 2^\delta \ge \nu > |\lambda|^W.
 \end{equation}
 \item The three universes have the same $V_\delta$. In particular, they agree on $\R$, $H$, $\mathcal P(H)$, $O(H)$, and $H^\omega$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) In $V$, $\mathbb Q$ has the $\mu$-chain condition and $\mathbb P$ is ${<}\mu$-closed. Easton's lemma~\cite[Lemma~2.1(1)]{FriedmanHonzik2008} gives ${<}\mu$-distributivity of $\mathbb P$ in $V'$. A well-ordering in $V'$ of any given set there reduces the assertion about its elements to the assertion about sequences of ordinals.

(ii) Distributivity preserves all cardinals at most $\mu$, the regularity of $\mu$, and the subsets of each ordinal below $\mu$. In particular, $\delta$ remains a strong limit of cofinality $\omega$. Since $|\mathbb P|^{V'}=\lambda<\nu$, the last forcing has the $\nu$-chain condition and preserves $\nu$. Hence $|\lambda|^W<\nu$ even if $\lambda$ ceases to be a cardinal. The $\nu$ Cohen subsets of $\delta$ remain distinct in $W$.

In $W$ choose an increasing sequence of cardinals $\delta_n$ cofinal in $\delta$. Each $\mathcal P(\delta_n)$ injects into $\delta$ by the strong limit property. Thus $A\mapsto(A\cap\delta_n)_{n<\omega}$ gives $2^\delta\le\delta^{\aleph_0}$. Coding graphs of maps $\omega\to\delta$ by subsets of $\delta$ gives the reverse inequality.

(iii) None of the three steps adds a bounded subset of $\delta$. For each $\alpha<\delta$, $V_\alpha^V$ has size less than $\delta$ in $V$ by inaccessibility, so a ground-model enumeration codes each of its subsets by a bounded subset of $\delta$. Induction on $\alpha<\delta$ now gives $V_\delta^V=V_\delta^{V'}=V_\delta^W$. All the indicated objects belong to this rank segment.
\end{proof}

\section{Uniform hereditary supports and admissible names}
\label{mod:support-section}

Let $\mathcal{G} \in V$ be the group of all old coordinate permutations of $H \times \mu \times \mu$ of the form
\begin{equation}\label{mod:group-action}
 (h, j, \alpha) \longmapsto \bigl(gh, \pi_h(j), \alpha\bigr), \qquad g \in O(H),\quad (\pi_h)_{h \in H} \in \Sym(\mu)^H,
\end{equation}
where the entire family $(\pi_h)_{h\in H}$ belongs to $V$. The group acts on $\mathbb P$ by permuting coordinates and on names in $V'$ by recursion, fixing every check-name $\check a$ for $a\in V'$. We call the elements with all $\pi_h=\mathrm{id}_\mu$ \emph{pure orthogonal transformations}, and those with $g=I$ \emph{pure copy permutations}. For a closed separable subspace $D\subseteq H$ and $\xi<\mu$, put
\begin{equation}\label{mod:stabilizers}
 \Fix(D, \xi) = \bigl\{(g, \pi) \in \mathcal{G} : g|_D = I \text{ and } \pi_h(j) = j \text{ for all } h \in D,\; j < \xi\bigr\},
\end{equation}
The subspace $D$ is old by Proposition~\ref{mod:external-universe}(iii). Let $\mathcal C_D$ be the subgroup of pure copy permutations that are the identity at every $h\in D$. A pair $(D,\xi)$ \emph{supports} a name $\tau$ if $\gamma\tau=\tau$ for every $\gamma\in\Fix(D,\xi)$.

\begin{lemma}\label{mod:orbit-bound}
Suppose $(D,\xi)$ supports a $\mathbb P$-name $\tau$ in $V'$.
\begin{enumerate}
 \item Each $(D',\xi')$ with $D'$ closed and separable, $D\subseteq D'$ and $\xi\le\xi'<\mu$, supports $\tau$.
 \item For each $\gamma=(g,\pi)\in\mathcal G$, some $(gD,\xi')$ with $\xi'<\mu$ supports $\gamma\tau$.
 \item The orbit $\{\gamma\tau:\gamma\in\mathcal G\}$ has size at most $\lambda$ in $V'$.
\end{enumerate}
\end{lemma}

\begin{proof}
The first assertion follows by inclusion of stabilizers. For (ii), choose $\xi'<\mu$ above all $\pi_h(j)$ with $h\in D$ and $j<\xi$. This is possible in $V$ by regularity of $\mu$ and $|D\times\xi|^V\le\delta$. Then $\gamma^{-1}\Fix(gD,\xi')\gamma\subseteq\Fix(D,\xi)$.

For (iii), two elements agreeing on $g|_D$ and on the values $\pi_h(j)$ for $(h,j)\in D\times\xi$ have quotient in $\Fix(D,\xi)$, so their images of $\tau$ agree. In $V$ there are fewer than $\delta$ choices for the first restriction and at most $\mu^\delta\le\lambda$ for the second. Since the group is old, this bound still holds in $V'$.
\end{proof}

For $p \in \mathbb{P}$ and closed separable $D \subseteq H$, write $p_D = p \upharpoonright (D \times \mu \times \mu) \in \mathbb{P}$.

\begin{lemma}[Compatibility via copy permutations]\label{mod:compatibility}
If $p, q \in \mathbb{P}$, $g \in O(H)$ satisfies $g|_D = I$, and $p_D$ is compatible with $q_D$, then there exists $\pi \in \mathcal{C}_D$ such that $\pi g p$ is compatible with $q$.
\end{lemma}

\begin{proof}
As $(gp)_D=p_D$, replace $p$ by $gp$. For each $h\notin D$, let $A_h,B_h$ be the copy indices used at $h$ by $p,q$, respectively. In $V$, each has size at most $\delta<\mu$. Swap $A_h$ with a set of the same size disjoint from $A_h\cup B_h$, and use the identity at all $h\in D$. The resulting $\pi\in\mathcal C_D$ makes $\pi p$ and $q$ overlap only over $D$, where they agree on their common domain.
\end{proof}

Recall that $\rho$ is a \emph{direct subname} of $\sigma$ if $(\rho, p) \in \sigma$ for some $p \in \mathbb{P}$, and a \emph{hereditary subname} if it lies in the reflexive transitive closure of this relation.

\begin{definition}[Admissible names]\label{mod:legal-names}
In $V'$, let $\Names$ consist of all $\mathbb P$-names $\sigma$ with the following properties.
\begin{enumerate}
 \item $|\tc(\{\sigma\})|^{V'}\le\lambda$.
 \item There is a closed separable \emph{common subspace} $B\subseteq H$ such that every hereditary subname $\rho$ of $\sigma$, including $\sigma$ itself, has a support
 \begin{equation}\label{mod:uniform-support}
  (B + F_\rho, \xi_\rho), \qquad \dim F_\rho < \infty,\quad \xi_\rho < \mu.
 \end{equation}
\end{enumerate}
The first condition bounds $\Names$ by the set $H_\nu^{V'}$, so Separation in $V'$ gives $\Names$ as a set. Put $\dot M=\{(\sigma,1):\sigma\in\Names\}$ and in $W$ define
\begin{equation}\label{mod:model-name}
 M = \dot{M}^G = \{\sigma^G : \sigma \in \Names\}.
\end{equation}
\end{definition}

The sum $B+F_\rho$ is closed. Projecting $F_\rho$ onto $B^\perp$ lets us write it as $B\oplus F_\rho$ after replacing $F_\rho$ by its projection. Only the finite-dimensional summand and the ordinal bound may vary with the subname.

\begin{lemma}\label{mod:transitive-model}
In $V'$, $\Names$ is closed under hereditary subnames and $\mathcal{G}$-invariant, so $\dot{M}$ is fixed literally by $\mathcal{G}$. In $W$, $M$ is a transitive set satisfying $H_\nu^{V'} \subseteq M$, and every $x \in M$ obeys the external hereditary bound
\begin{equation}\label{mod:hereditary-bound}
 |\tc(\{x\})|^W \le |\lambda|^W.
\end{equation}
\end{lemma}

\begin{proof}
A hereditary subname inherits the same common subspace and size bound. Under $\gamma=(g,\pi)$ the common subspace becomes $gB$ by Lemma~\ref{mod:orbit-bound}(ii). The translated name has at most $\lambda$ hereditary subnames, and the conditions in $\mathbb P$ together have hereditary size at most $\lambda$ in $V'$. Hence $\gamma\sigma\in\Names$ whenever $\sigma\in\Names$, and $\gamma\dot M=\dot M$.

Every element of $\tc(\{\sigma^G\})$ is the value of some hereditary subname of $\sigma$. This proves transitivity and~\eqref{mod:hereditary-bound}. For $a\in H_\nu^{V'}$, the check-name $\check a$ has hereditary size at most $\lambda$ and every hereditary subname is fixed by the whole group, so $a\in M$.
\end{proof}

\section{Verification of the base theory in \texorpdfstring{$M$}{M}}
\label{mod:axioms-section}

\begin{lemma}\label{mod:elementary-axioms}
The transitive set $M$ satisfies Extensionality, Foundation, Empty Set, Pairing, Union, Infinity, full Separation, and $\Pow(\omega)$, with $\R^M = \R^W$.
\end{lemma}

\begin{proof}
Transitivity gives Extensionality and Foundation. Check-names provide $\varnothing$, $\omega$, $\mathcal P(\omega)^W$, and $\R^W$, since these sets belong to $V_\delta^V$. For Pairing, take the two input names with the top condition. Use the closed linear span of their common subspaces and their two finite-dimensional root contributions, and bound both root ordinals by their maximum. For Union, use the name
\begin{equation*}
 \{(\rho,t):\exists\eta,p,q\ ((\eta,p)\in\sigma,\ (\rho,q)\in\eta,\ t\le p,q)\}.
\end{equation*}
Every automorphism fixing $\sigma$ fixes this name. Its strict subnames come from $\sigma$, and its hereditary size is at most $\lambda$ since $|\mathbb P|^{V'}=\lambda$. Directedness of the generic filter gives the required value.

For Separation on $\sigma^G$ with parameter names $\vec\tau$, relativize all quantifiers in $\varphi$ to the set-name $\dot M$. In $V'$ form
\begin{equation}\label{mod:separation-name}
 \bigl\{(\rho,q): \exists r\,((\rho,r)\in\sigma\land q\le r),\quad q\Vdash\varphi^{\dot M}(\rho,\vec\tau)\bigr\}.
\end{equation}
Combine the common subspaces and finite-dimensional root contributions of $\sigma,\vec\tau$ into one closed separable subspace and take the maximum of their root ordinals. The resulting stabilizer fixes~\eqref{mod:separation-name} by forcing symmetry and invariance of $\dot M$. The descendants and size bound are as for Union. The forcing theorem identifies its value with the required subset.
\end{proof}

\begin{proposition}[External countable closure and $\mathsf{DC}$]\label{mod:external-closure}\label{mod:countable-closure}
The set $M$ is closed under countable sequences in $W$, in the sense that
\begin{equation}\label{mod:closure-equation}
 ({}^\omega M)^W \subseteq M.
\end{equation}
In particular, $M \models \mathsf{DC}$.
\end{proposition}

\begin{proof}
Given $(x_n)_{n<\omega}\in({}^\omega M)^W$, choose in $W$ names $\sigma_n\in\Names$ with $\sigma_n^G=x_n$. As $\Names\in V'$, Proposition~\ref{mod:external-universe}(i) puts the sequence of names in $V'$. There choose common subspaces $B_n$ and root supports $(B_n+F_n,\xi_n)$ for the $\sigma_n$. Put
\[
 B = \overline{\Span}\bigcup_{n < \omega} (B_n + F_n), \qquad \xi = \sup_{n < \omega} \xi_n < \mu.
\]
The space $B$ is separable, and the ordinal bound follows from regularity of $\mu$ in $V'$. The pair $(B,\xi)$ supports every root $\sigma_n$. Each descendant retains its own finite-dimensional addition to $B$. The graph name for $n\mapsto\sigma_n$, using check-names of indices and the top condition in each ordered pair, thus has common subspace $B$ and hereditary size at most $\lambda$. It evaluates to the required sequence.

An internal serial relation on a nonempty set in $M$ is serial in $W$ by transitivity. Dependent Choice in $W$ gives a chain, and~\eqref{mod:closure-equation} places it in $M$.
\end{proof}

\begin{lemma}[Moving a separable subspace]\label{mod:move-subspace}
Let $B \subseteq B' \subseteq H$ be closed separable subspaces with $\dim(B' \ominus B) = \infty$. For any finite-dimensional $F \subseteq H$ and closed separable $C \subseteq H$, there exists an old orthogonal operator $g \in O(H)$ such that $g|_{B + F} = I$ and $gC \subseteq B' + F$.
\end{lemma}

\begin{proof}
Work in $V$, where all the given subspaces are available. Put $D=B+F$ and $C_0=\overline{P_{D^\perp}[C]}$. The space $(B'+F)\ominus D$ is separable and infinite-dimensional, since passing from $B$ to $D$ removes at most finitely many dimensions. Embed $C_0$ linearly and isometrically into it. Both $C_0$ and its image have orthogonal complements of Hilbert dimension $\aleph_1$ in $D^\perp$. Extend the embedding to an orthogonal map of $D^\perp$ onto itself and use the identity on $D$. The decomposition of each $c\in C$ into its two projections gives $gc\in B'+F$.
\end{proof}

\begin{proposition}[Full Collection]\label{mod:collection}
The structure $M$ satisfies the full Collection scheme.
\end{proposition}

\begin{proof}
Suppose $p\in\mathbb P$ forces $\forall x\in\sigma\,\exists y\in\dot M\,\varphi^{\dot M}(x,y,\vec\alpha)$, with $\sigma$ and the parameter names admissible. Choose a closed separable $B$ containing their common subspaces and their finite-dimensional root contributions. Extend it to a closed separable $B'$ with $B'\ominus B$ infinite-dimensional. We will move each witness into a position where $B'$ serves as the common subspace for the whole collection.

Work in $V'$. For each $(\rho,r)\in\sigma$, fix a support $(D_\rho,\xi_\rho)$ for $\rho$ with $D_\rho=B+F_\rho$ and $\dim F_\rho<\infty$. For each $q\le p,r$, choose $t\le q$ and $\tau\in\Names$ such that $t\Vdash\varphi^{\dot M}(\rho,\tau,\vec\alpha)$. Such a choice is possible after strengthening $q$, since the pairs of $\dot M$ are exactly $(\tau,1)$ for $\tau\in\Names$. There are at most $\lambda$ pairs of occurrences and conditions to consider.

Let $C_\tau$ be a common subspace for this witness. By Lemma~\ref{mod:move-subspace}, some $g\in O(H)$ fixes $D_\rho$ pointwise and sends $C_\tau$ into $B'+F_\rho$. As $(gt)_{D_\rho}=t_{D_\rho}$ extends $q_{D_\rho}$, Lemma~\ref{mod:compatibility} gives $\pi\in\mathcal C_{D_\rho}$ such that $\gamma t$ is compatible with $q$, where $\gamma=\pi g$. Take $u\le q,\gamma t$. The element $\gamma$ fixes $\rho$, every parameter name, and $\dot M$, since it fixes $D_\rho$ pointwise and moves no copy index there. Forcing symmetry gives
\begin{equation}\label{mod:moved-witness}
 u \Vdash \varphi^{\dot{M}}(\rho, \gamma\tau, \vec{\alpha}).
\end{equation}
Collect the resulting names $\gamma\tau$ in a set $\mathcal A$ and close under the stabilizer of $B'$ by putting
\begin{equation}\label{mod:collection-name}
 \beta = \bigl\{(\theta\zeta, 1) : \theta \in \Fix(B', 0),\; \zeta \in \mathcal{A}\bigr\}.
\end{equation}
The root of $\beta$ is fixed by $\Fix(B',0)$. Each hereditary subname of $\gamma\tau$ has a supporting subspace $gC_\tau+F'$ contained in $B'+F_\rho+F'$ for some finite-dimensional $F'$. The orthogonal part of $\theta\in\Fix(B',0)$ fixes $B'$ pointwise and takes $F_\rho+F'$ to a finite-dimensional space. Lemma~\ref{mod:orbit-bound}(i)--(ii) therefore gives the required supports with common subspace $B'$ for all descendants of $\beta$. Each of the at most $\lambda$ witnesses has at most $\lambda$ translates by Lemma~\ref{mod:orbit-bound}(iii), each of hereditary size at most $\lambda$. Thus $\beta\in\Names$.

For each $(\rho,r)\in\sigma$ the extensions $u$ in~\eqref{mod:moved-witness} are dense below $p,r$, and each forces a witness in $\beta$. Hence $p$ forces $\forall x\in\sigma\,\exists y\in\beta\,\varphi^{\dot M}(x,y,\vec\alpha)$. If each collected element is required to witness the formula for some input, apply Separation to $\beta$.
\end{proof}

\begin{theorem}\label{mod:base-theory}
The transitive set $M$ satisfies $\B$, $\R^M = \R^W$, and $({}^\omega M)^W \subseteq M$.
\end{theorem}

\begin{proof}
Combine Lemma~\ref{mod:elementary-axioms} and Propositions~\ref{mod:external-closure} and~\ref{mod:collection}.
\end{proof}

\section{A labeled Hilbert space without a countable power}
\label{mod:counterexample-section}\label{mod:sec-hilbert}

For $h\in H$ and $j<\mu$, define in $W$
\begin{equation}\label{mod:labels}
 \begin{aligned}
 r_{h,j}&=\{\alpha<\mu:(\textstyle\bigcup G)(h,j,\alpha)=1\},\\
 A_h&=\{r_{h,j}:j<\mu\},\qquad E=\{A_h:h\in H\}.
 \end{aligned}
\end{equation}
The corresponding names in $V'$ are $\dot r_{h,j}=\{(\check\alpha,p):p(h,j,\alpha)=1\}$, $\dot A_h=\{(\dot r_{h,j},1):j<\mu\}$, and $\dot E=\{(\dot A_h,1):h\in H\}$. For $\gamma=(g,\pi)\in\mathcal G$, the action on names gives
\begin{equation}\label{mod:canonical-label-action}
 \gamma\dot{r}_{h,j} = \dot{r}_{gh, \pi_h(j)}, \qquad \gamma\dot{A}_h = \dot{A}_{gh}, \qquad \gamma\dot{E} = \dot{E}.
\end{equation}

\begin{lemma}\label{mod:hilbert-labels}\label{mod:internal-hilbert}
The labels $r_{h,j}$ are pairwise distinct in $W$, so $h\mapsto A_h$ is a bijection from $H$ onto $E$. The operations
\begin{equation}\label{mod:hilbert-operations}
 A_h + A_k = A_{h+k}, \qquad a A_h = A_{ah}, \qquad \langle A_h, A_k \rangle_E = \langle h, k \rangle_H
\end{equation}
make $E$ a nonseparable real Hilbert space in $M$, externally isometric to $H$. The names of the carrier and structure graphs are admissible with common subspace $\{0\}$.
\end{lemma}

\begin{proof}
For two distinct pairs $(h,j),(k,l)$, extend any condition by assigning opposite bits at a common fresh ordinal $\alpha<\mu$. Such extensions are dense, so $1$ forces that the two labels differ. In particular, $1$ forces $\dot A_h\ne\dot A_k$ whenever $h\ne k$.

By~\eqref{mod:canonical-label-action}, the names $\dot r_{h,j},\dot A_h,\dot E$ have supports $(\R h,j+1),(\R h,0),(\{0\},0)$, respectively. Build the three graph names in~\eqref{mod:hilbert-operations} from the indicated tuples, using check-names for real scalars and the top condition for pairing. Linearity and preservation of inner products by $O(H)$ make the roots invariant. Each tuple and each intermediate pair is supported on the span of the finitely many vectors it uses. All these names have hereditary size at most $\lambda$, since $|H|^V<\delta$ and $\mu,|\mathbb P|^{V'}\le\lambda$.

The map $h\mapsto A_h$ is an isometry in $W$. Every Cauchy sequence in $M$ has a limit in $E$ in $W$, and this point belongs to $M$ by transitivity. Convergence is absolute because the norm and the reals agree. A countable dense sequence in $M$ would also be dense in $W$, contrary to the nonseparability of $H$.
\end{proof}

\begin{theorem}\label{mod:hilbert-counterexample}
In $M$ there is no set of all orthonormal sequences in $E$ and no set of all sequences in $E$. In particular, $(E^\omega)^W\notin M$ and $M\models\neg\BCE$.
\end{theorem}

\begin{proof}
By Proposition~\ref{mod:external-closure}, $M$ and $W$ have the same individual sequences in $E$. Suppose $\sigma\in\Names$ and $\sigma^G$ contains every orthonormal sequence in $E$. Let $B$ be a common subspace for $\sigma$. Since $B$ is separable and $H$ has Hilbert dimension $\aleph_1$, choose in $V$ an orthonormal sequence $(h_n)_{n<\omega}$ in $B^\perp$. Then $s=(A_{h_n})_{n<\omega}$ belongs to $M$. Let $\dot s$ be its graph name formed from $\check n$ and $\dot A_{h_n}$ at the top condition.

Since $s \in \sigma^G$, pick $(\rho, r) \in \sigma$ and $q \in G$ ($q \le r$) such that
\begin{equation}\label{mod:sequence-member}
 q \Vdash \rho = \dot{s}.
\end{equation}
Choose a support $(D,\xi)$ for $\rho$ with $D=B+F$ and $\dim F<\infty$. Some $h_m$ lies outside $D$, since $D\cap B^\perp$ is finite-dimensional. Let $g$ be the identity on $D$ and minus the identity on $D^\perp$. Then $gh_m\ne h_m$. As $(gq)_D=q_D$, Lemma~\ref{mod:compatibility} gives $\pi\in\mathcal C_D$ such that $\gamma q$ is compatible with $q$, where $\gamma=\pi g$. Now $\gamma\in\Fix(D,\xi)$ fixes $\rho$. Applying $\gamma$ to~\eqref{mod:sequence-member}, any common extension forces $\dot s=\gamma\dot s$, and hence $\dot A_{h_m}=\dot A_{gh_m}$ by~\eqref{mod:canonical-label-action}. This contradicts the inequality forced by $1$.
\end{proof}

\Needspace{13\baselineskip}
\part{Orthogonal Symmetry and Universal Duals}
\label{part:duals}

It remains to collect the full external dual of every internal Banach space. We first show that a finite-dimensional support for each vector in an isometric representation of $O(U)$ implies a uniform bound on the dimensions of supports for individual functionals. We then construct such a representation on each Banach space of $M$ and use it to give the dual an admissible name.

\section{Finite support in isometric representations of \texorpdfstring{$O(U)$}{O(U)}}
\label{sec:representation}\label{rep:section}

Throughout this section we work in $\mathsf{ZFC}$. Let $U$ be an infinite-dimensional real Hilbert space, let $X$ be a real Banach space, and let
\[
 R : O(U) \longrightarrow \Isom_{\mathrm{lin}}(X), \qquad g \longmapsto R_g,
\]
be a homomorphism into the group of surjective linear isometries of $X$. We impose no continuity assumption on $g\mapsto R_g$.

\begin{definition}\label{rep:support-definition}
A finite-dimensional subspace $F\subseteq U$ \emph{supports} $x\in X$ if $R_gx=x$ for every $g\in O(U)$ fixing $F$ pointwise. Write $Z=X^{O(U)}$ for the closed subspace of vectors fixed by every $R_g$. For a unit vector $u\in U$, let $r_u$ be the orthogonal reflection that negates $u$ and fixes $u^\perp$ pointwise.
\end{definition}

\begin{theorem}[Classification of representations with finite supports]\label{main:representation}\label{rep:classification}\label{rep:dual-support}
Suppose every vector in $X$ has a finite-dimensional support. Then for some integer $d\ge0$ there is an $O(U)$-equivariant Banach space isomorphism
\[
 X \;\cong\; Z \oplus U^d, \qquad Z = X^{O(U)},
\]
where $O(U)$ acts trivially on $Z$ and by its standard action on each copy of $U$. For each $\phi\in X^*$ there is a subspace $F_\phi\subseteq U$ of dimension at most $d$ such that $\phi\circ R_g=\phi$ whenever $g$ fixes $F_\phi$ pointwise.
\end{theorem}

For the rest of this section assume that every vector has a finite-dimensional support.

\subsection{Intersection of supports and minimal supports}

We first show how to realize an orthogonal transformation on finitely many directions. Let $F,C\subseteq U$ be finite-dimensional and suppose $g\in O(U)$ fixes $C$ pointwise. Put $E=P_{C^\perp}F$ and $S=E+gE\subseteq C^\perp$. The isometry $g|_E:E\to gE$ extends to an orthogonal map of $S$ by matching orthonormal bases of the two complements. Extend it by the identity on $S^\perp$ to obtain $k\in O(U)$. Then $k$ fixes $C$ pointwise and agrees with $g$ on $F$. By aligning the vectors of an orthonormal basis of $S$ with their images successively, we can write $k$ as a finite product of reflections with normals in $S$.

\begin{lemma}\label{rep:intersection}\label{rep:minimal-support}
If finite-dimensional subspaces $F_1, F_2 \subseteq U$ both support $x \in X$, then $F_1 \cap F_2$ supports $x$. Consequently, every $x \in X$ possesses a unique least finite-dimensional support $F_x$, satisfying $F_{R_g x} = g F_x$ for all $g \in O(U)$.
\end{lemma}

\begin{proof}
Put $C=F_1\cap F_2$. The subgroup $K$ generated by the pointwise stabilizers of $F_1$ and $F_2$ fixes $x$. We show that $r_w\in K$ for each unit $w\in C^\perp$. Choose a unit vector $e$ orthogonal to $F_1+F_2+\R w$. Set $L=F_1+F_2+\R w+\R e$, $T=L\cap C^\perp$, and $A=T\cap e^\perp$. In $A$ the orthogonal complement of $A\cap F_i^\perp$ is $F_i\cap C^\perp$. Since the latter two subspaces intersect trivially, $(A\cap F_1^\perp)+(A\cap F_2^\perp)=A$.

Choose a basis $v_1,\ldots,v_m$ of $A$ consisting of unit vectors in the union of these two summands. Each rotation in the plane spanned by $e,v_j$, extended by the identity on its orthogonal complement, fixes one $F_i$ pointwise and hence belongs to $K$. Let $K_0$ be the subgroup they generate. The map applying the $m$ rotations successively to $e$ has derivative at zero sending the coordinate vectors to $v_1,\ldots,v_m$, a basis of the tangent space to the unit sphere of $T$ at $e$. By the inverse function theorem the orbit $K_0e$ contains a spherical ball about $e$. Isometry gives a ball of the same radius about each orbit point, so the orbit is both open and closed. The sphere is connected since $e,w\in T$ are orthogonal. Thus $ke=w$ for some $k\in K_0$, and $r_w=kr_ek^{-1}\in K$ since $r_e$ fixes both $F_i$ pointwise.

For any $g$ fixing $C$ pointwise, the preceding finite-dimensional construction gives a product $k$ of reflections with normals in $C^\perp$ agreeing with $g$ on $F_1$. Thus $k\in K$, and $k^{-1}g$ fixes $F_1$ pointwise. It follows that $R_gx=x$.

Intersecting a support of minimum dimension with any other support shows that it is contained in every support. Conjugation carries supports of $x$ to supports of $R_gx$, and conjugating back proves $F_{R_gx}=gF_x$.
\end{proof}

\subsection{Reflection projections and vanishing of mixed terms}

For each unit vector $u \in U$, $P_u = \frac{1}{2}(I - R_{r_u})$ is a contractive projection onto $Y_u = P_u X$ ($R_{r_u}^2 = I$). When $u \perp v$, $r_u$ and $r_v$ commute, so $P_u P_v = P_v P_u$.

\begin{lemma}\label{rep:mixed-zero}\label{rep:line-support}
If $u \perp v$ are orthogonal unit vectors in $U$, then $P_u P_v = 0$. Consequently, for every unit vector $u \in U$, every $y \in Y_u$ is supported by the line $\R u$.
\end{lemma}

\begin{proof}
Suppose $0\ne z\in P_uP_vX$. Then $R_{r_u}z=R_{r_v}z=-z$. Choose a finite-dimensional support $F$ of $z$ containing $u,v$ and pairwise orthogonal copies $F_i=g_iF$ with $g_i\in O(U)$, $i\ge1$. Put $z_i=R_{g_i}z$, $u_i=g_iu$, and $v_i=g_iv$. Since $\|z_i\|=\|z\|$, completeness gives $z'=\sum_{i\ge1}2^{-i}z_i\in X$.

Both $r_{u_i}$ and $r_{v_i}$ negate $z_i$ under the representation and fix every $z_j$ with $j\ne i$. Thus $s_i=r_{u_i}r_{v_i}$ fixes $z'$ while $R_{r_{u_i}}z'=z'-2^{1-i}z_i\ne z'$. By Lemma~\ref{rep:minimal-support}, $s_iF_{z'}=F_{z'}$. Consequently the orthogonal projection $q_i=(I-s_i)/2$ onto $\Span\{u_i,v_i\}$ maps $F_{z'}$ into itself. Its image there is nonzero, since otherwise $r_{u_i}$ would fix $F_{z'}$ pointwise. These images are pairwise orthogonal, contradicting the finite dimension of $F_{z'}$.

Now let $y\in Y_u$. For each unit $v\perp u$, $P_vy=P_vP_uy=0$, so $R_{r_v}y=y$. Given $g$ fixing $u$, take a finite product $k$ of such reflections agreeing with $g$ on $F_y$. Both $k$ and $k^{-1}g$ fix $y$ under the representation, proving the assertion.
\end{proof}

\subsection{Linearity in the direction variable and finite multiplicity}

Fix a unit vector $e\in U$ and put $Y=Y_e$. For unit $u\in U$ define $J_uy=R_gy$ for $y\in Y$ and any $g$ with $ge=u$. By Lemma~\ref{rep:line-support}, this is independent of $g$. Since $R_gP_eR_g^{-1}=P_u$, the map $J_u:Y\to Y_u$ is a surjective linear isometry. Composition and the action of $r_u$ on $Y_u$ give
\begin{equation}\label{rep:J-covariance}
 R_g J_u = J_{gu}, \qquad J_{-u} = -J_u.
\end{equation}
Conjugation transports $P_w$ to $P_{gw}$, and $O(U)$ is transitive on ordered pairs of unit vectors with prescribed inner product. Hence $J_w^{-1}P_wJ_u$ depends only on $t=\langle w,u\rangle$. Denote this operator on $Y$ by $T_t$. By~\eqref{rep:J-covariance} and Lemma~\ref{rep:mixed-zero},
\begin{equation}\label{rep:T-basic}
 \|T_t\| \le 1, \qquad T_1 = I, \qquad T_0 = 0, \qquad T_{-t} = -T_t \qquad (t \in [-1, 1]).
\end{equation}

\begin{lemma}\label{rep:direction-linearity}
For all $t \in [-1, 1]$, $T_t = tI$. Extending $J$ homogeneously via $J_0 = 0$ and $J_h = \|h\| J_{h/\|h\|}$ ($h \in U \setminus \{0\}$) yields an $\R$-linear map $h \mapsto J_h \in \mathcal{L}(Y, X)$ satisfying
\begin{align}
 \|J_hy\| &= \|h\|\,\|y\|, \label{rep:J-norm}\\
 J_w^{-1}P_wJ_h &= \langle w,h\rangle I \qquad (\|w\|=1), \label{rep:coefficient-identity}\\
 R_gJ_h &= J_{gh}. \label{rep:J-general-covariance}
\end{align}
\end{lemma}

\begin{proof}
Let $u,w$ be unit vectors in the span of an orthonormal system $e_1,\ldots,e_m$. The product of the reflections $r_{e_j}$ sends $u$ to $-u$. By Lemma~\ref{rep:mixed-zero}, its image under $R$ is $\prod_j(I-2P_{e_j})=I-2\sum_j P_{e_j}$. Applying this to $J_u$ gives $-J_u$ by~\eqref{rep:J-covariance}, hence $J_u=\sum_jP_{e_j}J_u$. Writing $u_j=\langle e_j,u\rangle$, $w_j=\langle w,e_j\rangle$ and applying $J_w^{-1}P_w$ gives the two identities
\begin{equation}\label{rep:T-coordinate}
 J_u = \sum_{j=1}^m J_{e_j} T_{u_j}, \qquad T_{\langle w, u \rangle} = \sum_{j=1}^m T_{w_j} T_{u_j}.
\end{equation}
Take $u=ae_1+\sqrt{1-a^2}\,e_2$ and $w=be_1+\sqrt{1-b^2}\,e_3$ in~\eqref{rep:T-coordinate}. Since $T_0=0$, we obtain $T_{ab}=T_bT_a$ for $a,b\in[-1,1]$. For $s,t\ge0$ with $s+t\le1$, use the two unit vectors
\begin{equation*}
 \sqrt{s}\,e_1+\sqrt{t}\,e_2+\sqrt{1-s-t}\,e_j,\qquad j=3,4.
\end{equation*}
Their inner product is $s+t$, so $T_{s+t}=T_{\sqrt s}^2+T_{\sqrt t}^2=T_s+T_t$.

Additivity and $T_1=I$ give $T_t=tI$ for rational $t\in[0,1]$. For $0\le t\le 1/n$, $n\|T_t\|=\|T_{nt}\|\le1$. Thus $T_t$ is right-continuous at zero and, by additivity, continuous on $[0,1]$. Oddness gives $T_t=tI$ on the whole interval $[-1,1]$. By homogeneity, the first identity of~\eqref{rep:T-coordinate} becomes $J_h=\sum_j\langle e_j,h\rangle J_{e_j}$ for $h$ in the indicated span. Any two vectors lie in such a span, proving linearity. The norm, coefficient, and covariance identities follow from the definition of $J_h$, the formula for $T_t$, and~\eqref{rep:J-covariance}.
\end{proof}

\begin{lemma}\label{rep:invariant-decomposition}\label{rep:finite-multiplicity}
Let $e_1,\ldots,e_m$ be an orthonormal basis of a support $F$ of $x$. Let $s_F$ act as $-I$ on $F$ and as $I$ on $F^\perp$. Then $Q_F=\sum_{j=1}^m P_{e_j}=(I-R_{s_F})/2$ gives a decomposition
\begin{equation}\label{rep:vector-decomposition}
 x = x_0 + \sum_{j=1}^m J_{e_j} y_j, \qquad x_0 = (I - Q_F)x \in Z,\qquad y_j = J_{e_j}^{-1} P_{e_j} x \in Y,
\end{equation}
where $P_Z x = x_0$ defines a contractive projection onto $Z$ with $\|I - P_Z\| \le 1$. Moreover, $\dim Y < \infty$.
\end{lemma}

\begin{proof}
The product formula for orthogonal reflections gives $Q_F=(I-R_{s_F})/2$, independently of the basis. Enlarging $F$ to a finite-dimensional $F'$ adds projections with normals in $F^\perp$ and hence leaves $Q_Fx$ unchanged. Passing to the sum of two supports shows that $P_Zx=(I-Q_F)x$ is independent of the support. Using a common support for two vectors proves linearity.

For any unit $w$, take $F'=F+\R w$ and choose a basis of $F'$ beginning with $w$. Then $P_wQ_{F'}=P_w$, so $P_wx_0=0$. Thus every reflection fixes $x_0$ under the representation. Realizing each $g\in O(U)$ on $F_{x_0}$ by finitely many reflections gives $x_0\in Z$. Conversely, $Q_F$ annihilates $Z$. The formulas $(I\pm R_{s_F})/2$ give both norm bounds. For $y\in Y_u$ we may use $F=\R u$, so $P_Zy=0$.

For each fixed $x$, equations~\eqref{rep:vector-decomposition} and~\eqref{rep:coefficient-identity} put every $J_w^{-1}P_wx$, $\|w\|=1$, in $\Span\{y_1,\ldots,y_m\}$. If $Y$ were infinite-dimensional, take linearly independent unit vectors $b_i\in Y$ and an orthonormal sequence $u_i\in U$. The series $x=\sum_{i\ge1}2^{-i}J_{u_i}b_i$ converges by~\eqref{rep:J-norm}. But $J_{u_i}^{-1}P_{u_i}x=2^{-i}b_i$ for all $i$, contradicting the finite-dimensional bound for this $x$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:representation}]

Put $d=\dim Y$. If $d=0$, then $X=Z$ and $F_\phi=\{0\}$ suffices. Otherwise choose a normalized basis $b_1,\ldots,b_d$ of $Y$ with coordinate functionals $\beta_1,\ldots,\beta_d$. Give $Z\oplus U^d$ the sum norm and define
\[
 \Phi : Z \oplus U^d \longrightarrow X, \qquad \Phi(z, h_1, \ldots, h_d) = z + \sum_{j=1}^d J_{h_j} b_j.
\]
Lemma~\ref{rep:direction-linearity} makes $\Phi$ a linear equivariant contraction. Expanding each $y_i$ in~\eqref{rep:vector-decomposition} in the basis of $Y$ and grouping terms using linearity in the direction variable gives surjectivity. For $x=\Phi(z,h_1,\ldots,h_d)$ we recover $z=P_Zx$ and, by~\eqref{rep:coefficient-identity},
\begin{equation*}
 \beta_j(J_w^{-1}P_wx)=\langle w,h_j\rangle \qquad (\|w\|=1).
\end{equation*}
Thus $\Phi$ is injective and $\|h_j\|\le\|\beta_j\|\,\|x\|$, so $\|\Phi^{-1}x\|_\oplus\le(1+\sum_j\|\beta_j\|)\|x\|$.

For $\phi\in X^*$, the map $h\mapsto\phi(J_hb_j)$ is linear and bounded by~\eqref{rep:J-norm}. Riesz representation on $U$ supplies $a_j\in U$ for each $j$ such that
\begin{equation}\label{rep:dual-coordinate}
 \phi\bigl(\Phi(z,h_1,\ldots,h_d)\bigr)=\phi(z)+\sum_{j=1}^d\langle h_j,a_j\rangle.
\end{equation}
Put $F_\phi=\Span\{a_1,\ldots,a_d\}$. If $g$ fixes $F_\phi$ pointwise, then $\langle gh_j,a_j\rangle=\langle h_j,g^{-1}a_j\rangle=\langle h_j,a_j\rangle$. Equivariance and surjectivity of $\Phi$ give $\phi\circ R_g=\phi$.
\end{proof}

\section{Representatives invariant under copy permutations}
\label{dual:representatives}

Return to $M=\dot M^G$ in $W=V'[G]$. Fix a real Banach space $\mathcal X$ of $M$ with carrier $X$. Choose admissible names for the carrier and the graphs of addition, scalar multiplication, and the norm. Write $\dot{\mathcal X}$ for the resulting tuple and $\dot X$ for the carrier name. Take a closed separable subspace $B\subseteq H$ containing the common subspaces and the finite-dimensional root contributions of these names. Each root is fixed by $\mathcal C_B$ and by all pure orthogonal transformations fixing $B$ pointwise. Every descendant has a support $(B\oplus F,\xi)$ with $F\subseteq B^\perp$ finite-dimensional and $\xi<\mu$.

\begin{lemma}\label{dual:banach-cardinality}\label{dual:smallness}
In $\mathsf{ZFC}$, every real Banach space $Y$ satisfies $|Y|^{\aleph_0}=|Y|$ \textup{(\cite[Lemma~12.4]{Sun})}. The space $\mathcal X$ is complete in $W$, where
\[
 |X|^W < \delta, \qquad \bigl|(X^*)^W\bigr|^W < \delta.
\]
\end{lemma}

\begin{proof}
A finite-dimensional space has cardinality one or $2^{\aleph_0}$. For $Y$ infinite-dimensional, let $\kappa=\dens(Y)$. Approximation by sequences from a dense set gives $|Y|\le\kappa^{\aleph_0}$. By recursion choose unit vectors $(u_\alpha)_{\alpha<\kappa}$ with pairwise distances greater than $1/2$. At stage $\alpha$ the closed span of the preceding vectors is proper, since it is finite-dimensional if $\kappa=\aleph_0$ and has density at most $\max(\aleph_0,|\alpha|)<\kappa$ otherwise. Apply Riesz's lemma to that span.

The map $a\mapsto\sum_{n<\omega}16^{-n-1}u_{a(n)}$ embeds $\kappa^\omega$ as a set into $Y$. At the first differing coordinate $m$ the difference of the corresponding terms has norm greater than $16^{-m-1}/2$, while the remaining tail has norm at most $(2/15)16^{-m-1}$. Hence $|Y|=\kappa^{\aleph_0}=|Y|^{\aleph_0}$.

By Proposition~\ref{mod:external-closure}, every external Cauchy sequence in $X$ belongs to $M$. The Cauchy and convergence criteria are absolute because the norm, carrier, and real numbers agree. Thus $\mathcal X$ is complete in $W$. There, Lemma~\ref{mod:transitive-model} and~\eqref{mod:arithmetic} give $|X|\le|\lambda|<\delta^{\aleph_0}$. If $|X|\ge\delta$, the identity just proved would imply $|X|=|X|^{\aleph_0}\ge\delta^{\aleph_0}$, a contradiction. Since $\delta$ is a strong limit, $|X^*|\le|\R|^{|X|}\le 2^{\max(|\R|,|X|)}<\delta$.
\end{proof}

\begin{lemma}[Locality]\label{dual:locality}
In $V'$, if every parameter name in $\vartheta$ is fixed by $\mathcal{C}_D$ and $p \Vdash \vartheta$, then $p_D \Vdash \vartheta$.
\end{lemma}

\begin{proof}
If $p_D$ failed to force $\vartheta$, some $q\le p_D$ would force $\neg\vartheta$. By Lemma~\ref{mod:compatibility}, some $\pi\in\mathcal C_D$ makes $\pi p$ compatible with $q$. But $\pi p$ forces $\vartheta$ by symmetry.
\end{proof}

By external completeness, some condition in $G$ forces $\dot{\mathcal X}$ to be a real Banach space. Restricting it to $B$ by Lemma~\ref{dual:locality} gives $p_0\in G$ forcing the same assertion, with $(p_0)_B=p_0$. Let $\tau$ be a direct subname of $\dot X$. Call a condition $r$ \emph{consistent for $\tau$ over $B$} if for every $\pi\in\mathcal C_B$ and every $u\le r,\pi r$ we have $u\Vdash\tau=\pi\tau$.

\begin{lemma}[Density of copy-consistent conditions]\label{dual:consistent-density}\label{dual:restrict-consistency}
Below any $q\le p_0$ forcing $\tau\in\dot X$, the conditions consistent for $\tau$ over $B$ are dense. If $r\le q$ is consistent and $(D,\xi)$ supports $\tau$, where $D=B\oplus F$ and $\dim F<\infty$, then $a=r_D$ forces $\tau\in\dot X$ and is itself consistent for $\tau$ over $B$.
\end{lemma}

\begin{proof}
Fix such a support $(D,\xi)$. If consistency fails at $r$, we can strengthen a common extension to get $u\le r,\pi r$ forcing $\tau\ne\pi\tau$ for some $\pi\in\mathcal C_B$. Replace $\pi$ by the permutation $\pi'$ that agrees with it on $D\setminus B$ and is the identity elsewhere. Then $\pi'\tau=\pi\tau$ since $(\pi')^{-1}\pi\in\mathcal C_D$. Also $u\le\pi'r$, since $\pi'r$ agrees with $\pi r$ over $D$ and with $r$ elsewhere. Thus a failure can always be witnessed by a permutation acting only on $D\setminus B$.

If density fails, strengthen $q$ so that no extension is consistent. Then $F\ne\{0\}$, since otherwise $\mathcal C_B$ fixes $\tau$. Choose in $V$ a sequence $(\gamma_i)_{i<\omega}$ of group elements whose orthogonal parts $g_i$ fix $B$ pointwise and send $F$ to pairwise orthogonal subspaces $F_i\subseteq B^\perp$. Take the copy permutations to be the identity on $B$. Choose them successively so that the conditions $\gamma_iq$ use disjoint sets of labels $(h,j)$ outside $B$. At most $\delta$ labels need to be avoided at each stage, and $\mu=\delta^+$. The conditions agree over $B$, and the entire sequence was chosen in $V$, so $w=\bigcup_{i<\omega}\gamma_iq$ belongs to the old partial order $\mathbb P$.

Put $\tau_i=\gamma_i\tau$ and $D_i=B\oplus F_i$. Each $\gamma_i$ fixes $p_0$ and all structure names and normalizes $\mathcal C_B$. Hence $w$ forces $\tau_i\in\dot X$ for each $i$, and no extension of $\gamma_iq$ is consistent for $\tau_i$. In $V'$ use the graph name for the sequence $(\tau_i)_{i<\omega}$. The map $b(x)=x/(1+\|x\|)$ takes values in the open unit ball and has inverse $y\mapsto y/(1-\|y\|)$ there. By completeness, $w$ forces the following series to converge in $\dot X$. Strengthening $w$ and reading a member pair of $\dot X$, choose a direct subname $\rho$ and $s\le w$ such that
\begin{equation}\label{dual:copy-series}
 s \Vdash \rho = \sum_{i < \omega} 2^{-i-1} b(\tau_i).
\end{equation}
The name $\rho$ has a support $(B\oplus L,\eta)$ with $L$ finite-dimensional in $B^\perp$. Only finitely many of the mutually orthogonal $F_i$ can meet $L$ nontrivially. Choose $i$ with $F_i\cap L=\{0\}$. Since $s\le\gamma_iq$, the first paragraph gives a copy permutation $\pi$ acting only on $D_i\setminus B$ and $u\le s,\pi s$ forcing $\tau_i\ne\pi\tau_i$. Now $D_i\cap(B\oplus L)=B$ and $D_i\cap D_j=B$ for $j\ne i$. Thus $\pi$ fixes $\rho$, the other $\tau_j$, and all structure names. The condition $u$ forces both~\eqref{dual:copy-series} and its translate. Subtracting these convergent series yields $b(\tau_i)=b(\pi\tau_i)$, contradicting injectivity of $b$.

Finally, $\mathcal C_D$ fixes both $\tau$ and $\dot X$, so $a=r_D$ forces membership by Lemma~\ref{dual:locality}. If consistency failed at $a$, take $\pi$ acting only on $D\setminus B$ and $v\le a,\pi a$ forcing $\tau\ne\pi\tau$. The conditions $r,\pi r$ agree outside $D$ and have compatible restrictions to $D$, so $r\cup\pi r$ is a condition. By Lemma~\ref{mod:compatibility}, some $\theta\in\mathcal C_D$ makes $\theta v$ compatible with this union. Since $\theta$ fixes $\tau$ and $\pi\tau$, a common extension forces inequality by symmetry and equality by consistency of $r$.
\end{proof}

\begin{lemma}\label{dual:patched-name}\label{dual:representative-coverage}
In $V'$ define the family of representatives
\begin{equation}\label{dual:T-family}
 \mathcal T=\{\eta\in\Names:B\text{ is a common subspace for }\eta,\quad
     \forall\pi\in\mathcal C_B\ (\pi\eta=\eta)\}.
\end{equation}
Then every vector $x \in X$ admits a representative $\eta \in \mathcal{T}$ with $\eta^G = x$.
\end{lemma}

\begin{proof}
Take $(\tau,t)\in\dot X$ with $t\in G$ and $\tau^G=x$. Choose $q\in G$ below $p_0,t$, so $q\Vdash\tau\in\dot X$. Fix a support $(D,\xi)$ for $\tau$, where $D=B\oplus F$. By Lemma~\ref{dual:consistent-density} and genericity, some $r\in G$ below $q$ is consistent. Put $a=r_D\in G$. For a name $\zeta$ and a condition $c$ define $\zeta\mathbin{\downarrow}c=\{(\theta,u):\exists v\,((\theta,v)\in\zeta\land u\le v,c)\}$. This name evaluates to $\zeta$'s value if the filter contains $c$ and to the empty set otherwise. Form
\begin{equation}\label{dual:patched-name-equation}
 \widehat\tau=\bigcup_{\pi\in\mathcal C_B}(\pi\tau)\mathbin{\downarrow}(\pi a).
\end{equation}
In any generic filter containing $a$, the identity term contributes the value of $\tau$. Each other active term contributes the same value by consistency of $a$ from Lemma~\ref{dual:restrict-consistency}. Therefore $a\Vdash\widehat\tau=\tau$.

Left translation permutes the terms of~\eqref{dual:patched-name-equation}, so $\mathcal C_B$ fixes $\widehat\tau$. Choose $\xi'<\mu$ above $\xi$ and all copy indices used by $a$, possible by regularity of $\mu$ in $V$. Every element of $\Fix(D,\xi')$ fixes $a$ and $\tau$ and normalizes $\mathcal C_B$, so it fixes $\widehat\tau$. Strict descendants come from translates $\pi\tau$ with common subspace $B$. By Lemma~\ref{mod:orbit-bound}(iii) there are at most $\lambda$ such translates, and at most $\lambda$ possible conditions $\pi a$. Each term has hereditary size at most $\lambda$, hence so does the union. This proves $\widehat\tau\in\mathcal T$ and $\widehat\tau^G=x$.
\end{proof}

\begin{proposition}[Induced $O(U)$-representation on $X$]\label{dual:actual-action}
Set $U = B^\perp$, identifying $O(U)$ with the pure orthogonal transformations in $\mathcal{G}$ fixing $B$ pointwise. Then setting
\begin{equation}\label{dual:action}
 R_g(\eta^G) = (g\eta)^G \qquad \bigl(g \in O(U),\; \eta \in \mathcal{T},\; \eta^G \in X\bigr)
\end{equation}
defines in $W$ a linear isometric representation $R : O(U) \to \Isom_{\mathrm{lin}}(X)$ in which every vector $x \in X$ admits a finite-dimensional support $F \subseteq U$.
\end{proposition}

\begin{proof}
Each $g\in O(U)$ is old by Proposition~\ref{mod:external-universe}(iii). It preserves the common subspace $B$ and normalizes $\mathcal C_B$, so it permutes $\mathcal T$. For any statement true in $W$ about the values of representatives, the structure graphs, and real scalars, choose $p\in G$ forcing the statement with those names and check-names for scalars. All these parameters are fixed by $\mathcal C_B$. Thus $p_B\in G$ forces the same statement by Lemma~\ref{dual:locality}. Since $gp_B=p_B$, symmetry gives the translated statement in this same extension.

Applying this argument to membership in $\dot X$ and equality of representatives proves that~\eqref{dual:action} is a well-defined map into $X$. The action on names gives $R_gR_h=R_{gh}$ and $R_I=I$, so each $R_g$ is onto. Applying the argument to the graphs of addition, scalar multiplication, and the norm shows that $R_g$ is a linear isometry. Finally, if $(B\oplus F,\xi)$ supports $\eta$ and $g$ fixes $F$ pointwise, then $g\in\Fix(B\oplus F,\xi)$ and $R_g(\eta^G)=\eta^G$.
\end{proof}

\section{Collecting the full external dual in \texorpdfstring{$M$}{M}}
\label{dual:collection-section}

Since $B$ is separable, $U=B^\perp$ is infinite-dimensional. Apply Theorem~\ref{main:representation} in $W$ to the representation in Proposition~\ref{dual:actual-action}. For each $\phi\in(X^*)^W$ there is a finite-dimensional $F_\phi\subseteq U$ such that
\begin{equation}\label{dual:functional-support}
 g|_{F_\phi} = I \;\Longrightarrow\; \phi \circ R_g = \phi \qquad \bigl(g \in O(U)\bigr).
\end{equation}
We will encode individual functionals by their values on a short family of representatives. Distributivity places both the family of representatives and the collection of value tables in $V'$.

\begin{lemma}\label{dual:short-representatives}\label{dual:old-tables}
There are sets $\mathcal T_0\subseteq\mathcal T$ and $\mathcal F\subseteq(\R^{\mathcal T_0})^{V'}$ in $V'$ with the following properties.
\begin{enumerate}
 \item $|\mathcal{T}_0|^{V'} < \delta$, $g\mathcal{T}_0 = \mathcal{T}_0$ for all $g \in O(U)$, and $\{\eta^G : \eta \in \mathcal{T}_0\} = X$;
 \item $|\mathcal{F}|^{V'} < \delta$, and $\mathcal{F} = \{f_\phi : \phi \in (X^*)^W\}$ where $f_\phi(\eta) = \phi(\eta^G)$ for $\eta \in \mathcal{T}_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
In $W$, select one representative for each $x\in X$ by Lemma~\ref{dual:representative-coverage}. Close this family under $O(U)$ to obtain $\mathcal T_0$. By~\eqref{dual:action} its values still lie in $X$. Lemma~\ref{dual:smallness} and preservation of $O(U)$ give $|\mathcal T_0|^W\le |X|^W\cdot|O(U)|^W<\delta$. Enumerate $\mathcal T_0$ by an ordinal less than $\delta$. This is a sequence of elements of the fixed set $\mathcal T\in V'$, so Proposition~\ref{mod:external-universe}(i) puts the enumeration in $V'$. Its range is $\mathcal T_0$, and the same enumeration witnesses the size bound in $V'$.

For each $\phi\in(X^*)^W$, read the values of $f_\phi$ along this enumeration. The resulting sequence of reals has length less than $\mu$ and all reals belong to $V'$. Distributivity therefore puts $f_\phi$ in $(\R^{\mathcal T_0})^{V'}$. The family $\mathcal F$ has size at most $|(X^*)^W|^W<\delta$ in $W$. A short enumeration of $\mathcal F$ now has values in a fixed set in $V'$. Applying distributivity once more puts the enumeration and its range in $V'$ and proves the second size bound.
\end{proof}

Write $\langle\eta,\zeta\rangle^\bullet$ for the Kuratowski ordered-pair name formed with top conditions. In $V'$ define
\begin{align}
 \dot L_f &= \{(\langle\eta,\check{f(\eta)}\rangle^\bullet,1):\eta\in\mathcal T_0\}
     \qquad(f\in\mathcal F),\label{dual:graph-names}\\
 \dot{\mathcal D} &= \{(\dot L_f,1):f\in\mathcal F\}.\label{dual:all-graphs-name}
\end{align}
In the fixed extension, representatives of the same vector have the same $f_\phi$-value. Since they cover $X$, we have $\dot L_{f_\phi}^G=\phi$ as a graph and $\dot{\mathcal D}^G=(X^*)^W$. For $g\in O(U)$, reindex the pairs in $g\dot L_{f_\phi}$ by $\eta=g\zeta$. The real at $\eta$ is $f_\phi(g^{-1}\eta)=\phi((g^{-1}\eta)^G)=(\phi\circ R_{g^{-1}})(\eta^G)$. As $g$ fixes the check-names of these reals, we obtain the literal identity of names
\begin{equation}\label{dual:literal-equivariance}
 g \dot{L}_{f_\phi} = \dot{L}_{f_{\phi \circ R_{g^{-1}}}}.
\end{equation}

\begin{theorem}[Full external duals]\label{dual:legal-dual-name}\label{dual:full-dual}
The name $\dot{\mathcal D}$ is admissible with common subspace $B$. Thus for every real Banach space $\mathcal X$ of $M$, the full external dual $(X^*)^W$ belongs to $M$ and equals the internal dual $(X^*)^M$. In particular, $M\models\BD$.
\end{theorem}

\begin{proof}
In $V'$, choose root supports $(B+F_\eta,\xi_\eta)$ for $\eta\in\mathcal T_0$. Since $|\mathcal T_0|^{V'}<\delta<\mu$ and $\mu$ is regular in $V'$, we have $\xi=\sup_{\eta\in\mathcal T_0}\xi_\eta<\mu$.

Consider a pure copy permutation fixing every index below $\xi$ at each $h\in B$. Its part outside $B$ belongs to $\mathcal C_B$ and fixes all representatives. Its part on $B$ acts identically outside $B$ and fixes all indices below $\xi_\eta$ on $B$, so it belongs to $\Fix(B+F_\eta,\xi_\eta)$ for each $\eta$. Hence the permutation fixes every $\dot L_f$ and the whole name $\dot{\mathcal D}$.

For $g\in O(U)$, precomposition by $R_{g^{-1}}$ permutes the external dual. Thus~\eqref{dual:literal-equivariance} gives $g\dot{\mathcal D}=\dot{\mathcal D}$. If $g$ fixes $F_\phi$ pointwise, then~\eqref{dual:functional-support} also gives $g\dot L_{f_\phi}=\dot L_{f_\phi}$. Factoring an element of the relevant stabilizer into its orthogonal and copy parts now gives root supports $(B,\xi)$ for $\dot{\mathcal D}$ and $(B+F_\phi,\xi)$ for $\dot L_{f_\phi}$.

These support assertions hold in $V'$. Indeed, each $F_\phi$ is an old subspace by Proposition~\ref{mod:external-universe}(iii), and literal invariance is absolute because the group, the names, and the recursive action are the same in $V'$ and $W$. For each table $f\in\mathcal F$ this gives a witness in $V'$ separately.

Each intermediate singleton, unordered pair, and ordered pair in~\eqref{dual:graph-names} is supported by $(B+F_\eta,\xi_\eta)$, since the other entry is a check-name. Deeper descendants inherit the common subspace $B$ from $\eta$ or are fixed by the whole group. Both index sets have size less than $\delta$ in $V'$, and each representative has hereditary size at most $\lambda$. Hence $|\tc(\{\dot{\mathcal D}\})|^{V'}\le\lambda$, proving admissibility.

It follows that $(X^*)^W=\dot{\mathcal D}^G\in M$. By transitivity every external functional belongs to $M$. Being a function on $X$ with values in $\R$, linearity, and boundedness are absolute between the two models, since the carrier, structure graphs, and real bounds are shared. Thus the collected set is exactly $(X^*)^M$.
\end{proof}

\section{Consequences for operator spaces and open questions}
\label{sec:consequences}\label{sec:freiling}

\begin{proof}[Proof of Theorem~\ref{main:separation}]
Theorem~\ref{mod:base-theory} gives a transitive set $M$ satisfying
$\B$, containing all reals of $W$, and closed under countable sequences
in $W$. By Theorem~\ref{dual:full-dual}, the external dual of every
Banach space in $M$ belongs to $M$. Lemma~\ref{mod:internal-hilbert} and
Theorem~\ref{mod:hilbert-counterexample} give a nonseparable Hilbert
space $E$ in $M$ for which $(E^\omega)^W\notin M$. Countable closure
implies that every member of $(E^\omega)^W$ belongs to $M$, so the
internal failure is exactly $M\models\neg\BCE$. The forcing argument
over $\mathsf{ZFC}+\SC$ therefore gives \eqref{eq:main-consistency}.
\end{proof}

\begin{corollary}\label{cor:independence}
If $\mathsf{ZFC}+\SC$ is consistent, then $\BCE$ is independent of
$\B+\BD$.
\end{corollary}

\begin{proof}
Theorem~\ref{main:separation} gives the negative instance.
Every model of $\mathsf{ZFC}$ satisfies $\B+\BD+\BCE$.
\end{proof}

The same Hilbert space witnesses the failure of three operator
collection principles. For Banach spaces $A$ and $X$, write
$\mathcal L(A,X)$, $\mathcal K(A,X)$, and $\mathcal N(A,X)$ for the
classes of bounded, compact, and nuclear linear operators from $A$ to $X$.
Compactness means that the closure of the image of the closed unit ball
is compact for set-indexed open covers. A nuclear representation has
the form $Ta=\sum_n\phi_n(a)y_n$, where each $\phi_n$ is a bounded
linear functional on $A$, each $y_n$ belongs to $X$, and
$\sum_n\|\phi_n\|\|y_n\|<\infty$. The assertions that the respective
classes are sets for every pair of Banach spaces are denoted by
$\BO$, $\BK$, and $\BN$. Write $\BPow$ for the assertion that
$\Pow(X)$ holds for every Banach carrier $X$.
The global equivalences are proved in \cite[Theorem~11.1]{Sun}.
We give the witnesses here.

\begin{proposition}\label{cor:power-obstruction}\label{cor:operator-obstruction}
In $\B$, if $X$ is a nonzero normed space and $\Pow(X)$ holds, then
$X^\omega$ exists as a set. For the space $E$ in
Theorem~\ref{main:separation}, none of the four collections
\[
 \mathcal P(E),\qquad \mathcal L(\ell^1(\omega),E),\qquad
 \mathcal K(\ell^1(\omega),E),\qquad \mathcal N(\ell^1(\omega),E)
\]
is a set in $M$. In particular,
\[
 M \models \BD + \neg\BO + \neg\BK + \neg\BN + \neg\BPow.
\]
\end{proposition}

\begin{proof}
Fix a unit vector $u\in X$ and put $b(x)=x/(1+\|x\|)$. The map $b$
is injective with image in the open unit ball. The open unit balls
centered at $3nu$ are pairwise disjoint, so $j(n,x)=3nu+b(x)$
injects $\omega\times X$ into $X$. Taking inverse images under $j$
by Replacement gives $\Pow(\omega\times X)$ from $\Pow(X)$.
Separation then collects all graphs of functions $\omega\to X$.

For each individual sequence $x=(x_n)_{n<\omega}$ in $E$, form in $M$
the operator
\begin{equation}\label{eq:nuclear-code}
 T_x a = \sum_{n<\omega} a_n\,2^{-n-1} b(x_n)
 \qquad(a\in\ell^1(\omega)).
\end{equation}
Each coordinate functional has norm one, and
$\sum_n 2^{-n-1}\|b(x_n)\|\le 1$. Thus the series gives a nuclear
representation. Completeness gives the value at each $a$, and
Replacement gives the graph. The finite-rank truncation at $n<m$
has error at most $2^{-m-1}$ in operator norm. It follows in $W$
that the closure of the unit-ball image is compact. The two models
have the same domain, codomain, and norm graphs. Membership in this
closure can be tested with rational radii, so the closure is the
same in both models. Each open cover in $M$ is an open cover in $W$
by the same rational-ball test. A finite subcover found in $W$
belongs to $M$ because $M$ contains every finite set of its elements.
This proves compactness in $M$.

Suppose one of the three operator classes were a set $\mathcal A$ in $M$.
Use Separation to retain the operators $T\in\mathcal A$ satisfying
$\|Te_n\|<2^{-n-1}$ for every $n$. For each such $T$, Replacement gives
a sequence
\[
 s_T(n)=\frac{Te_n}{2^{-n-1}-\|Te_n\|}.
\]
Every $T_x$ satisfies the inequalities, and $s_{T_x}=x$.
A second application of Replacement would collect all sequences in
$E$, contradicting Theorem~\ref{mod:hilbert-counterexample}.
\end{proof}

\begin{proposition}\label{scope:ground-core}\label{scope:freiling-failure}
The model $M$ of Theorem~\ref{main:separation} satisfies
$V_\delta^V=V_\delta^W\subseteq M$. It contains a well-ordering of $\R$
and every finite iterated power set $\mathcal P^k(\R)$. Over $\B$,
a well-ordering of $\R$ refutes $\mathsf{F}$. Consequently,
\[
 M\models\B+\BD+\neg\BCE+\neg\mathsf F.
\]
\end{proposition}

\begin{proof}
Proposition~\ref{mod:external-universe}(iii) and
Lemma~\ref{mod:transitive-model} yield
$V_\delta^V=V_\delta^W\subseteq H_\nu^{V'}\subseteq M$.
The desired well-ordering and finite iterates belong to $V_\delta^V$.

Work now in $\B$ and use the real coding of Section~\ref{intro:coding}
to transfer a well-ordering of $\R$ to $S=[0,1]^\omega$.
Define an equivalence relation on $S$ by
\[
 s\sim t\quad\Longleftrightarrow\quad
 \exists m,n<\omega\ \forall k<\omega\ (s_{m+k}=t_{n+k}).
\]
Let $r(t)$ be the least element of the class of $t$ and put
$f(t)=\ran(r(t))$. Separation forms each class inside $S$, and
Replacement gives $f$. Each range is countable and admits a real-coded
Borel null cover. For any $s\in S$, we have $d_i(s)\sim s$ for all $i$,
so $f(d_i(s))=\ran(r(s))$. The representative $r(s)$ shares a tail
with $s$. Hence $s_i\in f(d_i(s))$ for all sufficiently large $i$,
which rules out every possible witness to $\mathsf{F}$.
\end{proof}

\Needspace{13\baselineskip}
\subsection{Open questions}

The proof of Theorem~\ref{main:separation} uses a supercompact cardinal
to arrange a failure of the singular cardinal hypothesis at a strong
limit $\delta$ of countable cofinality. The inequality
$\delta^+\le|\lambda|^W<2^\delta=\delta^{\aleph_0}$ bounds the size of
every Banach carrier in $M$ strictly below $\delta$. The proof gives
an upper bound on the consistency strength of the separation.

\begin{question}\label{question:strength}
Can the large-cardinal hypothesis in Theorem~\ref{main:separation} be
weakened or removed? In particular, does $\Con(\mathsf{ZFC})$ imply
$\Con(\B+\BD+\neg\BCE)$?
\end{question}

Both random constructions satisfy $\mathsf{F}$ but fail $\BD$.
The model with universal duals and no countable power for $E$ retains
a well-ordering of the reals. This leaves a strengthening of the
global question from \cite[Question~11.14]{Sun}.

\begin{question}\label{question:freiling}
Does $\B+\mathsf F+\BD$ prove $\BCE$? If not, under what consistency
assumptions can one obtain a model of $\B+\mathsf F+\BD+\neg\BCE$?
\end{question}

\Needspace{9\baselineskip}
\phantomsection

\end{document}